\documentclass[11pt]{article}
\usepackage{publication_style}
\RequirePackage{amsmath,amssymb,amsthm,mathtools}
\newtheorem{theorem}{Theorem}[section]
\newcommand{\mscclassification}[2]{%
  \par\smallskip
  \noindent{\small\textit{MSC2020.} Primary #1. Secondary #2.\par}%
}
\newcommand{\R}{\mathbb R}
\newcommand{\Ih}{E_{\mathrm{ico}}}
\newcommand{\E}{\mathcal E}
\newcommand{\Ico}{\Ih}
\newcommand{\rr}{R_*}

\hypersetup{pdftitle={Quantitative stability of the 13-atom Lennard--Jones icosahedron},pdfauthor={Kerem Kat}}
\title{Quantitative stability of the 13-atom Lennard--Jones icosahedron}
\author{Kerem Kat\\[2pt]
 \small Independent Researcher\\
 \small\texttt{keremkat@gmail.com}\\
 \small\href{https://orcid.org/0009-0005-5871-5185}{ORCID iD 0009-0005-5871-5185}}
\date{}
\begin{document}
\maketitle
\begin{abstract}
We quantify how close thirteen atoms in three dimensions must be
to a centred regular icosahedron when their Lennard--Jones energy
is close to its minimum of $-287282/6481$. Within $0.02$ of the
minimum, each labelled configuration has a unique nearest minimizer.
Straight interpolation toward it decreases the energy strictly off
the minimizing orbit. In units of the optimal shell radius, the
energy excess is at least $23.5$ times the squared displacement.
We determine the limit and first variation of the best coefficient
as the energy allowance tends to zero. For sufficiently small positive
allowances the extremal deformation is unique up to symmetry and
begins with opposite twists of two pentagons about a fivefold axis.

Our proof of global optimality and uniqueness uses geometric
reinsertion and a weighted centroid identity to find an atom close
to all twelve others. A sharp spherical comparison determines the
shell and bounds its deviations from equality. Computer-assisted checks certify the
polynomial and matrix inequalities in exact arithmetic.
\end{abstract}
\mscclassification{90C26}{90C31, 52C35, 82B21}

\section{Main results}\label{sec:results}
The centred regular icosahedron has long been the candidate for the
thirteen-atom Lennard--Jones minimum~\cite{hp,wd,ccd}.
HenryHe520~\cite{oma} formalized the global minimum and its equality case in Lean.
We use the arithmetic centroid to bound how far a cluster can move
from the minimizing orbit for a given energy increase.

For distinct $x_1,\ldots,x_n\in\R^3$ let
\[
 \mathcal E(X)=\sum_{i<j}4\bigl(\lVert x_i-x_j\rVert^{-12}
                                  -\lVert x_i-x_j\rVert^{-6}\bigr),
 \qquad E_n=\inf_X\mathcal E(X).
\]
Energies are in units of the pair well depth, so an excess of $0.02$
means two per cent of that depth. In pair-minimum units the distance
$r$ is the original distance divided
by $2^{1/6}$. The pair energy becomes $W(r^2)$ with $W(q)=q^{-6}-2q^{-3}$.

\begin{theorem}\label{th:global}
For every thirteen distinct points in $\R^3$,
\[
 \E(X)\ge E_{13}=\Ih=-\frac{287282}{6481}.
\]
Equality holds exactly for the vertices of a regular icosahedron of
circumradius $\rr=(19443/24256)^{1/6}$ in pair-minimum units together
with its centre, up to translation, rotation and permutation.
\end{theorem}

Why must a central atom appear? The energy controls a sum over
$78$ pairs, whereas we need twelve distance bounds at the \emph{same}
atom. We locate one atom near the centroid and show that even a
single long spoke from it would contradict the trial energy.
Once the twelve bounds hold, equality in a spherical inequality
forces the icosahedral shell. The argument requires no assumption
on the contact graph.

\textbf{Units and distance to the minimum.}
Unless stated otherwise, lengths are in pair-minimum units.
In shell units we divide these lengths once more by $\rr$, so that
the trial vertices lie on the unit sphere. We call the twelve
centre--vertex pairs spokes.

How close must a nearly minimizing cluster be to this icosahedron?
Write $X_*$ for the configuration in \Cref{th:global}, and call any isometric
copy with any labelling a \emph{trial}. In pair-minimum units put
\[
 \Delta(X)=\E(X)-\Ico,\qquad
 \delta(X)=\frac{1}{\rr}\min_{a,O,\pi}
 \left(\sum_{i=1}^{13}|x_i-a-Ox_{*,\pi(i)}|^2\right)^{1/2}.
\]
Here $a\in\R^3$, $O\in O(3)$ and $\pi$ permutes the labels. Matching
centroids leaves a compact minimization. We keep the scale fixed and
use the full displacement norm in shell radii.

\begin{theorem}\label{th:stability}
For every thirteen distinct points in $\R^3$,
\[
 \Delta(X)\ \ge\ \min\{1/50,\,23.5\delta(X)^2\}.
\]
More precisely, $0<\Delta\le1/50$ implies $\Delta>23.5\delta^2$,
and $0<\Delta\le10^{-3}$ implies $\Delta>24.91\delta^2$.
Every stationary configuration outside the trial orbit has
$\E>\Ico+1/50$. Throughout $\Delta\le1/50$ the nearest labelled
minimizer is unique. Straight interpolation toward it decreases
the energy strictly until the minimum is reached.
\end{theorem}

For example, at excess $0.001$ the combined displacement is less than
$0.00634$ shell radii. The same alignment controls all 78 distances.
The argument also describes the geometry of the whole sublevel.

\begin{corollary}\label{th:sublevel}
For $0\le e\le1/50$, straight-line projection gives an equivariant
strong deformation retraction of $\Delta\le e$ to the trial orbit.
For $e>0$ in this range the centred labelled sublevel is equivariantly
homeomorphic to the closed unit normal disk bundle of the centred
trial orbit, with fibre dimension $33$. Modulo isometries and
relabellings the sublevel is a closed $33$-ball modulo the action
of the full icosahedral symmetry group on the normal space.
\end{corollary}

How much can the quadratic coefficient increase as the energy
allowance shrinks? For $e>0$ define
\[
 m(e)=\inf_{0<\Delta(X)\le e}\frac{\Delta(X)}{\delta(X)^2}.
\]
This is the best coefficient for that allowance over all thirteen-atom configurations.

\begin{theorem}[Finite windows and small excess]\label{sharpmodulus}
Each row gives strict bounds $m_-<m(e)<m_+$.
\[
 \begin{array}{c@{\qquad}cc}
 e&m_-&m_+\\ \hline
 0.02&23.5&24.661\\
 0.001&24.91&24.9454
 \end{array} \tag{M}\label{eq:windows}
\]
The function $m$ extends analytically to zero from the right, with
\[
 m(e)=\lambda-\kappa e+O(e^2),\qquad
 m(0)=\lambda=\frac{3145287269}{126010083},\qquad
 15.2618<\kappa<15.2619.
\]
For all sufficiently small $e>0$ the infimum is attained at
$\Delta=e$ on a single orbit under isometries and permutations.
To first order the displacement twists the two pentagons in
opposite senses about a fivefold axis. No positive window admits
the coefficient $\lambda$.
\end{theorem}

The limit is about $24.9606$, and \eqref{eq:slope} gives $\kappa$ exactly.
The bounds in \eqref{eq:windows} hold independently of how far the axial branch persists.

\tableofcontents

\subsection*{Earlier comparisons}
The geometry has a long history. Frank~\cite[p.~44]{frank} compared
a central atom surrounded by the twelve face centres of a regular
dodecahedron with the two close-packed environments. Those face
centres form an icosahedron. Hoare and Pal~\cite[Section~7, Fig.~5]{hp}
obtained the centred icosahedron by adding an atom to a twelve-atom
cluster and relaxing the coordinates. They reported radial and shell
edge lengths of about $0.964$ and $1.013$ in our units
\cite[p.~7, Fig.~2]{hpn}. Their later comparison with crystalline
clusters distinguishes lattice and optimized energies
\cite[Table~1]{hpc}. The same candidate appears in
Wales and Doye~\cite[Table~1]{wd} and the Cambridge Cluster
Database~\cite{ccd}.

Barr\'on-Romero~\cite[Section~III]{barron} claims global optimality
and uniqueness. Equation~(2) there estimates the energy from the
number of bonds by a linear approximation. To use it for an exclusion one
would need a one-sided bound on the energies at each bond count.
The comparison of polyhedra in Table~IV also leaves the question
of which geometries must be examined. We start with arbitrary
distinct points and derive the central atom from minimality.

Jung~\cite[Remark~4.1 and Theorem~4.2]{jung} obtains the exact
icosahedral energy $-287282/6481$ and compares it with the minimum
for the cuboctahedron. That comparison fixes the two geometries
and optimizes their respective scales. \Cref{th:global} establishes the
minimum over all configurations of thirteen distinct points in $\R^3$.

The proof in Open Math Agents~\cite{oma} uses a smoothed geometric
median to locate a suitable atom, then an annular inequality to force
equal radii. Its circumradius $\rho$ satisfies
$\rho^6=19443/12128=2\rr^6$ in the original length units.
Our centroid and shell comparisons retain explicit error terms.
\Cref{window,modulus} use them to control an entire
energy sublevel and identify the least costly deformations.

For five atoms Vanaret and coauthors reported the first numerical
optimality proof with Charibde. Vanaret~\cite[Sections~7.3--7.3.3]{vanaret}
gives the coordinate box and the tolerance $10^{-9}$.
Kuznetsov and Sahinidis~\cite[Section~5, Table~3 and following discussion]{ks}
report global solutions for five and six atoms with the
general-purpose solver BARON. Li~\cite[Theorems~1.1--1.2]{li} uses spectral
Gram relaxations to establish uniqueness of the octahedron for six
atoms and the pentagonal bipyramid for seven. Shen~\cite{shen}
also treats seven atoms using a graph of weak interactions.
For eight atoms Hu~\cite[Theorem~1.1 and Corollary~1.2]{hu}
establishes uniqueness of the capped pentagonal bipyramid by a
computer-assisted graph classification and local rigidity estimates.
Our argument for thirteen atoms uses no smaller-cluster optimum.

For the Thomson problem, Xie~\cite[Sections~5--11]{xie} proves
uniqueness of the Coulomb energy minimizer for thirteen points on
the unit sphere, up to orthogonal transformations and relabelling.
The proof combines a finite classification of contact patterns with
three-point semidefinite bounds and a quantitative local argument.
Here the shell radii can vary, and we locate the central atom without
enumerating contact graphs.

Local certification answers a different question. Mehta, Hauenstein
and Wales~\cite{alpha} applied Smale's $\alpha$-theory to the known
minima and transition states for $7\le n\le14$. This tests convergence
of individual approximations to stationary points. The exclusion in
\Cref{th:stability} also covers stationary points absent from
any catalogue.

\subsection*{Proof guide}
\begin{center}\small
\begin{tabular}{@{}lll@{}}
\toprule
Result & Proof & Key step\\
\midrule
\Cref{th:global} & \Crefrange{sec:binding}{sec:return} & Locate the centre and force equality\\
\Cref{th:stability} & \Cref{window,modulus} & Align the shell and bound the energy\\
\Cref{th:sublevel} & \Cref{window} & Prove descent along each normal ray\\
\Cref{sharpmodulus} & \Cref{modulus} & Minimize the quartic on the lowest modes\\
\bottomrule
\end{tabular}
\end{center}

We need two origins. The centroid gives an exact relation among the
thirteen positions, but no atom need occupy it. An atom chosen as
origin gives twelve radial interactions and a force equation at the
origin. The main step is to pass from the first description to the second.
At the centroid
we may weight the relation among positions separately at each atom.
At a chosen atom we may use the vanishing force there to obtain
equality at the three shell angles.

First, strict binding gives existence, and a spherical Fourier
average bounds how close a pair can be. A geometric insertion
argument then shows that deleting one or two atoms must cost a
definite amount of binding (\Cref{sec:binding}). This is where
we use global minimality. The bound applies even though the remaining
atoms need not be stationary. \Cref{sec:projection} uses it to
exclude long lists of projected positions and hence to bound every
centroid radius.

\Cref{sec:sharp} solves the problem with a suitable atom
already identified. The angular comparison is sharp enough to
determine all distances at equality. \Cref{sec:return} shows
why the required atom must exist. It first rules out an empty inner
ball about the centroid. Separation then singles out one label, so
a single long distance from that label can be counted without
averaging over possible choices of the centre.

\Cref{window} uses the errors in the shell comparison and
rank three to identify one labelling. Minimizing outside a neighbourhood
of the trial extends the stationary estimates to arbitrary near
minimizers. A local derivative estimate proves strict descent and
gives \Cref{th:sublevel}. \Cref{modulus} completes
\Cref{th:stability} by splitting the displacements into their
equal and opposite parts on antipodal pairs. It also proves
\Cref{sharpmodulus} by identifying the five lowest modes
and minimizing the first correction on their unit sphere.
\Cref{app:local} supplies the local quadratic estimates.

The finite parts of these arguments cover closed intervals of real
parameters. \Cref{app:data} records the rational coefficients.
\Cref{sec:return} explains the two sign calculations and their
shared inputs. \Cref{tab:replay} collects the verification commands.

\subsection{Scale, attainment and the trial}\label{sec:scale}
For a shape of $n\ge2$ atoms define the inverse-power sums
$S_p=\sum_{i<j}r_{ij}^{-p}$ in pair-minimum units.
A common positive dilation $\sigma$ has energy
\begin{equation}\label{eq:scale}
 t^2 S_{12}-2t S_6=S_{12}(t-S_6/S_{12})^2-S_6^2/S_{12},\qquad t=\sigma^{-6}.
\end{equation}
Both $S_{12}$ and $S_6$ are positive. The unique optimizing scale has $t=S_6/S_{12}$.
At a stationary configuration, differentiating in this dilation gives $S_{12}=S_6$.

For the trial shape, set the shell radius to one. The twelve vertices can be
obtained by normalizing the cyclic coordinate permutations of
$(0,\pm1,\pm\varphi)$, with $\varphi=(1+\sqrt5)/2$. Dot products give five
vertices of each distinct nonantipodal inner product $\pm1/\sqrt5$ per
vertex. Including the centre, the squared lengths $q=r_{ij}^2$ and multiplicities are
\[
\begin{array}{c|rrrr}
 q &1&2(1-1/\sqrt5)&2(1+1/\sqrt5)&4\\
 \text{multiplicity}&12&30&30&6 .
\end{array}
\]
Thus $S_6=1137/32$ and $S_{12}=58329/2048$. Formula~\eqref{eq:scale} gives
$\rr^6=S_{12}/S_6=19443/24256$ for the unique optimal shell radius in these units,
and energy $\Ih=-S_6^2/S_{12}$. Central inversion permutes the vertices, so allowing
an orthogonal change of coordinates introduces no extra equality class for
this trial configuration.

\textbf{Attainment.}
A minimum exists. Indeed proceed by induction from one point.
For each proper partition into clusters, translate minimizing
clusters far enough apart for all interactions between them to be
strictly negative. The infimum is strictly below the sum of the
cluster minima. In a minimizing sequence no distance can approach
zero since the other terms are bounded below. Pass to a subsequence
on which every distance converges in $[0,\infty]$. Finite limiting
distance defines an equivalence relation by the triangle inequality.
More than one class would contradict strict binding since interactions
between classes vanish. After translation the sequence is bounded,
so a subsequence attains the infimum in the limit.

Every minimizer is stationary, meaning that its gradient vanishes
at each atom. In particular, for arbitrary velocities fixed at the
configuration, the sum of the pair derivatives is zero.

\section{Separation and the cost of deleting atoms}\label{sec:binding}
Write $P(r)=-W(r^2)$ and call a sum of $P$ the binding.
In this section and the next we use $B_0=44.326<-\Ih$ as a lower
bound on the optimal binding.

For comparison, Yuhjtman~\cite[Corollary~3.3]{yuhjtman} gives a
uniform separation bound of $0.684$ for global minimizers of every
size. In units where the dimer length is $2^{1/6}$ this is about
$0.767764$~\cite{kw}. Our thirteen-atom bound below corresponds to
approximately $0.915031$ in those units and uses only the trial energy threshold.

\begin{lemma}\label{lem:floor}
\emph{Separation.} If thirteen distinct atoms have $\E\le\Ih$,
every pair distance exceeds $d=0.8152$.

\emph{Binding.} For every $s\ge1$ and every configuration of $s$
distinct atoms, without an energy hypothesis, the binding is at most
\[
 M(s)=\min\left\{\binom s2,\,0.416\binom s2+1.357s\right\}.
\]
\end{lemma}
\begin{proof}
Put $J(a)=\sin(a)/a$, continuously extended at zero, and
$g(r)=c_{\rm F}+w_1J(k_1r)+w_2J(k_2r)$.
Use the two rows below, with all entries divided by $10^{12}$.
\begin{center}
\small
\begin{tabular}{@{}rrrrr@{}}
\toprule
$c_{\rm F}$ & $k_1$ & $k_2$ & $w_1$ & $w_2$\\\midrule
-328887729905 & 3927735378534 & 5101247790402 & 2137373100053 & 1579504968684\\
-415872031623 & 4370414588144 & 4648777592553 & 2332104988522 & 381096466663\\
\bottomrule
\end{tabular}
\end{center}
The small slack is deliberate. We fitted each row for tangency at
two radii (near $1$ and $1.71$) and rounded the constant down,
leaving gaps of order $10^{-11}$ there. The proof uses the printed
rationals directly.

Both rows give $g(r)<W(r^2)$ for $r>0$. Averaging
$|\sum_i e^{ik\omega\cdot x_i}|^2$ over the unit sphere gives
$\sum_{i,j}J(kr_{ij})\ge0$. Thus the sum of $g$ over unordered pairs
is at least $L_s=\binom s2c_{\rm F}-s(w_1+w_2)/2$.
The second row and $P\le1$ give $M(s)$ directly. For the first row the stronger
inequality $W(r^2)-g(r)>\Ih-L_{13}$ holds for $0<r\le d$.
Even one such pair would exceed the total available slack.

Here are the exact sign tests for these assertions. For $r\ge3$ use
$c_{\rm F}+\sum_iw_i/(3k_i)<-2/3^6$. Else replace $J(a)$ by
$\sum_{j=0}^{40}(-1)^ja^{2j}/(2j+1)!$, an upper bound since the
omitted terms decrease in magnitude starting with a negative term.
Multiply the slack, subtracting the indicated budget where applicable
before multiplication, by $r^{12}$. In $u=(r/3)^2$ this gives
\[
 1-2\cdot3^6u^3-3^{12}u^6
 \left(c_{\rm F}+\text{budget}+\sum_{i=1}^2w_i
 \sum_{j=0}^{40}\frac{(-9 k_i^2 u)^j}{(2j+1)!}\right).
\]
Use budget zero on $[0,1]$ for both rows and $\Ih-L_{13}$ on
$[0,(d/3)^2]$ for the first. Rescale each interval to $[0,1]$.
For degree $n$, replace $u^i$ at Bernstein index $j$ by
$\binom ji/\binom ni$ (zero for $j<i$). Positive coefficients
prove positivity by the binomial theorem. Otherwise split at the
midpoint by repeated adjacent averaging, using the left and reversed
right boundaries of the resulting triangle for the two children.
Exact rational subdivision succeeds within depth 40
(\texttt{exact/frequencies.py}).
\end{proof}

\begin{lemma}[Reinsertion]\label{lem:reinsertion}
In a global minimum for thirteen atoms, removing any one or two atoms loses binding
strictly greater than three or six respectively, counting each
lost pair once.
\end{lemma}
\begin{proof}
We first prove a geometric alternative for $m$ sites separated by
more than $4/5$. Either a new site can make at least three unit
contacts while staying at distance at least one from every site,
or the old sites have at most $2m$ pairs at distance at most
$\sqrt2$. Assume throughout the geometric argument that the
insertion is impossible.

\textbf{Which caps can overlap?}
Write $S_i$ for the unit sphere about site $i$ and call $i$
\emph{exposed} if some point of $S_i$ lies outside all other open
unit balls. Fix such an $i$. For $r_{ij}<2$ the open ball about
$j$ cuts out an open cap $C_j$ on $S_i$. Its axis points towards
$j$, and the cosine rule gives its angular radius
$\alpha_j=\arccos(r_{ij}/2)$. Let $U$ be the union of the caps.

If a point on the rim of $C_j$ is outside $U$, it is at unit
distance from $i,j$ and at distance strictly greater than one
from every other site. Indeed any third equality would allow the
insertion. By continuity and finiteness the same strict inequalities
hold on a neighbourhood along the rim. Thus the part of the rim
outside $U$ is both open and closed in that circle. Connectedness
puts the entire rim outside $U$.

Every cap lies in one with such a rim. To see this, join a point
of $S_i\setminus U$ by a path on $S_i$ to a point of $C_k$.
At the last point outside $U$ the path meets the rim of some
$C_j$, since only finitely many caps occur. Near this point no
other cap is present. The rest of the path must therefore enter
$C_j$ and can never leave it, as its rim avoids $U$.
Now $C_k$ meets $C_j$ and misses its rim. Since $C_k$ is
connected, $C_k\subseteq C_j$.

In particular each maximal cap has its rim outside $U$.
Two maximal caps that meet must contain one another by the same
connectedness argument. Equal caps have identical axes and radii,
hence the same defining site. Nor can two distinct maximal rims
touch, since their common point would allow an insertion.
Thus distinct maximal caps have disjoint closures. Each maximal
rim also witnesses that its defining site $j$ is exposed.

\begin{figure}[htbp]
\centering
\includegraphics[width=\linewidth]{output/figures/caps.png}
\caption{Nested caps on $S_i$. Left, the view along the axis of
$C_j$. Right, a great circle through the axes, with angular
coordinates measured from the axis of $C_j$. The example uses
$\alpha_j=60^\circ$, $\alpha_k=22^\circ$, $\theta=28^\circ$.
The right endpoint of the smaller arc gives
$\theta+\alpha_k\le\alpha_j$. The sketch illustrates containment
alone.}
\label{fig:caps}
\end{figure}

\textbf{Every site is exposed.}
In each component of the graph $r_{ij}<2$, choose a site extreme
in a generic direction. Moving one unit from it in that direction
gives a point outside the other open balls in the component.
Sites in other components are at least two units from the chosen
site, so they cannot cover that point either.

If some site is hidden, its component contains an edge from an
exposed to a hidden site. Choose a closest exposed--hidden pair
$i,k$ among all sites. Then $r_{ik}<2$, and on $S_i$ the cap
$C_k$ lies in a maximal cap $C_j$ with $j$ exposed, so $j\ne k$.
On the great circle through the axes, the far rim of $C_k$ is at
angle $\theta+\alpha_k$ from the axis of $C_j$, where
$\theta=\angle jik$ (\Cref{fig:caps}). Containment gives
$\theta\le\alpha_j-\alpha_k$, also for coincident axes. Hence
\[
 r_{ik}\cos\theta\ge 2\cos\alpha_k\cos(\alpha_j-\alpha_k)
 =r_{ij}+2\sin\alpha_k\sin(\alpha_j-\alpha_k)\ge r_{ij}.
\]
The cosine rule now gives
$r_{jk}^2\le r_{ik}^2-r_{ij}^2<r_{ik}^2$, contradicting minimality
of the exposed--hidden distance.

\textbf{Counting close neighbours.}
Take any $i$ and a neighbour $k$ with $r_{ik}\le\sqrt2$.
If $C_k$ lay properly inside a maximal $C_j$, separation would give
$\pi/4\le\alpha_k\le\alpha_j<3\pi/8$, since $2\cos(3\pi/8)<4/5$.
Substitute $r_{i\ell}=2\cos\alpha_\ell$ in the cosine rule to get
\[
 r_{jk}^2\le 4\bigl(\cos^2\alpha_j+\cos^2\alpha_k
 -2\cos\alpha_j\cos\alpha_k\cos(\alpha_j-\alpha_k)\bigr)
 =4\sin^2(\alpha_j-\alpha_k)<(4/5)^2.
\]
Thus all these caps are maximal. Their closures are disjoint and
each has angular radius at least $\pi/4$, so their axes make
angles strictly greater than $\pi/2$.

Five such unit vectors in $\R^3$ would be affinely dependent.
Separate the positive and negative coefficients of a dependence
and divide by their common total magnitude. This gives equal
convex combinations on disjoint supports. Their inner product
is negative by the angle condition, yet equals a squared norm.
Thus each site has at most four close neighbours. Counting each
pair twice gives the promised bound $2m$. Since $P\le1$ and
$P$ decreases beyond one, the binding is at most
\[
 C(m)=2m+\tfrac{15}{64}\left(\binom m2-2m\right),
 \qquad P(\sqrt2)=15/64 .
\]

\textbf{The cost of deletion.}
Now delete $k\in\{1,2\}$ atoms. If this loses at most $3k$,
the remaining binding is at least $B_0-3k>C(13-k)$.
The separation from \Cref{lem:floor} exceeds $4/5$.
By contraposition we can insert an atom with three unit contacts and
all other distances at least one, gaining strictly more than three
since each other interaction contributes positive binding.
The separation remains above $4/5$. For $k=2$ the new binding
exceeds $B_0-3>C(12)$, so repeat. The result contradicts minimality.
\end{proof}

\section{A bound on the greatest centroid radius}\label{sec:projection}
\begin{lemma}\label{lem:projection}
Let $c$ be the arithmetic mean of the thirteen positions in a global
minimum. Then $R=\max_i|x_i-c|<2.2$.
\end{lemma}
\begin{proof}
Choose an atom $a$ farthest from the centroid $c$ and put
$R=|a-c|$. Project onto the oriented line from $a$ towards $c$.
Sort the projections $s_i$ measured from $a$, starting at index zero.
The choice of $a$ gives $s_0=0$ since
\[
 s_i=R+(x_i-c)\cdot(c-a)/R\ge R-|x_i-c|\ge0
\]
for the position $x_i$ of each atom. The arithmetic mean of the
$s_i$ is exactly $R$. Each successive gap is at most one. Across a larger gap every
crossing pair would have distance greater than one. Moving one side
towards the other would strictly decrease every crossing energy
to first order, contradicting stationarity. Thus $s_i\le i$, and
ties are allowed.

Suppose $R\ge2.2$. Use closed intervals $[l_i,h_i]$ for the sorted
projections, initially $[0,i]$ for $0\le i\le12$.
Discard a box if $\sum_i h_i<13\cdot2.2$.

\textbf{Estimating a row.}
If $m\ge1$ sites lie at projected displacement at least $t\ge0$
to the right of $i$, some squared distance to $i$ is at least
\[
 q(t,m)=t^2+d^2(m-1)/(2m).
\]
Indeed the mean squared distance is the squared displacement of the
group centroid plus $m^{-2}$ times the sum of the $\binom m2$
internal squared distances. Define
$p(t,m)=P(\sqrt{\max(1,q(t,m))})$.
Order sites $i+1,\ldots,j$ by actual distance to $i$. Among the first
$k$ at least $i+k-s+1$ have index at least $s$ for each $i<s\le i+k$.
Choose exactly $i+k-s+1$ such sites. The $k$th distance is at least
the largest distance in this subset.
Since $P$ decreases beyond one and is bounded above by one everywhere,
the row binding is at most
\[
 U_+(i,j)=\sum_{k=1}^{j-i}\min_{i<s\le i+k}
 p\big((l_s-h_i)_+,i+k-s+1\big).
\]
This argument allows the order in space to differ from the projection
order. Reverse indices and negate projections, interchanging and
negating interval endpoints, to get $U_-(i,j)$ for the row from $j$
back to $i$. Discard if $\min(U_+(0,12),U_-(0,12))\le3$ or
$U_+(0,12)+U_+(1,12)\le6$, by \Cref{lem:reinsertion}.

\textbf{Estimating the whole list.}
Starting with $D(i,i)=0$, use
\[
 D(i,j)=\min\{M(j-i+1),U_+(i,j)+D(i+1,j),U_-(i,j)+D(i,j-1)\}.
\]
The first term bounds the whole interval. The other two remove an
endpoint and account separately for its row. Discard if $D(0,12)<B_0$
or if for any $0\le k<12$,
\[
 D(0,k)+D(k+1,12)+
 \sum_{i\le k<j}p((l_j-h_i)_+,1)<B_0.
\]
These terms count every pair once. Each evaluation of $p$ rounds
up to a multiple of $10^{-6}$ by integer division. In particular,
if $q=a/b\ge1$ then $p=b^3(2a^3-b^3)/a^6$.

\textbf{Cover.}
Bisect a widest interval, preferring the smallest index $i$.
Round the midpoint $b$ down to a multiple of $10^{-4}$. In the
lower child replace $h_j$ by $\min(h_j,b+(j-i)_+)$, and in the
upper child replace $l_j$ by $\max(l_j,b-(i-j)_+)$. These bounds
follow from order and the unit gap inequality. Both children
include their side of the common boundary. An unresolved interval
of width at most $10^{-4}$ at the selected index fails the test.
The integer recursion in \texttt{exact/centroid.py} with row bounds in
\texttt{exact/projection.py} discards every leaf (\Cref{tab:replay}).
This is a cover of continuous projections, including mean exactly $2.2$.
\end{proof}

\section{The sharp comparison about an atom}\label{sec:sharp}
Our comparison is a Delsarte-type linear programming bound~\cite{dgs}
with stationarity multipliers. On the unit sphere the icosahedron
is a sharp configuration in the sense of Cohn and Kumar. Its three inner products and spherical $5$-design property give a
tight bound for every completely monotone function of squared
distance~\cite[Table~1 and Theorem~1.2]{ck}. Here the shell radii
can vary and the Lennard--Jones potential increases beyond its
minimum. We use matrix coefficients to couple the radii and
the force equations to obtain contact at the three angles.

\begin{lemma}\label{lem:sharp}
Suppose a stationary thirteen-atom configuration has one atom within
$1.4\rr$ of all twelve others. Its energy is at least $\Ih$, with
equality only on the trial orbit.
\end{lemma}
\begin{proof}
Assume $\E\le\Ih$ and put the distinguished atom at the origin.
In pair-minimum units all distances exceed $0.8152$ by \Cref{lem:floor}.
Measure lengths now in
units of $\rr$, put $y=\rr^{-6}$ and write the twelve points relative to
the distinguished atom as $r_i n_i$ with $|n_i|=1$. Then
\[
 V(Q)=y^2 Q^{-6}-2y Q^{-3},\qquad
 \psi(x)=y x^{-7}-y^2x^{-13},\qquad \sum_i \psi(r_i)n_i=0.
\]
The last equation is the force balance at the origin. Every $r_i>0.84$
and every squared pair distance $Q>0.68$, by taking sixth powers.
For a pair write $x=r_i$, $z=r_j$, $t=n_i\cdot n_j$ and
$Q=x^2+z^2-2xzt$.

\textbf{Design of the comparison.}
We want to distribute the excess among the $66$ shell pairs so that
each share is nonnegative and vanishes at the trial angles. Simply
splitting each spoke energy among its eleven incident shell pairs
would give the same share of the spoke energy at all three angles,
although the three shell energies differ. We therefore adjust the
shares before comparing them with zero.

First we may add a radial first variation, since stationarity makes
its sum zero. Second we may pair the force equation at the origin
with any weighted sum of directions. Finally we may subtract a
kernel whose sum over all ordered pairs, including the diagonal, is
nonnegative. The diagonal must then be included in the cost assigned
to each vertex. These three choices give the radial velocities $D_i$,
the force weights $F_i$ and the matrices $\mathsf M_k$ below.

Use column vectors $v_i$ specified below, rational columns $f,u$,
and symmetric positive semidefinite matrices $\mathsf M_0,\dots,\mathsf M_9$. Set
$D_i=v_i^{\mathsf T}u$, $F_i=v_i^{\mathsf T}f$ and use the Legendre polynomials
$P_k(1)=1$. Define
\begin{align*}
 K_{ij}(t)&=\sum_{k=0}^9 P_k(t)\,v_i^{\mathsf T}\mathsf M_k v_j
                  +t(F_i \psi(z)+F_j \psi(x)),\\
 G_i&=\bigl(V(r_i^2)+12 \psi(r_i)D_i-K_{ii}(1)/2\bigr)/11,\\
 \mathcal S_{ij}&= V(Q)+2V'(Q)\{D_i(x-zt)+D_j(z-xt)\}\\
 &\hspace{12mm} +G_i+G_j-\Ico/66-K_{ij}(t).
\end{align*}
To see the positivity used here, take real spherical harmonics
$Y_{km}$ orthonormal for surface area measure on the unit sphere.
With this normalization the addition formula~\cite[Theorem~3.3]{dgs} reads
$P_k(n\cdot n')=\frac{4\pi}{2k+1}\sum_{m=-k}^kY_{km}(n)Y_{km}(n')$.
Factoring $\mathsf M_k=R_k^{\mathsf T}R_k$ therefore makes $\sum_{i,j}P_k(n_i\cdot n_j)v_i^{\mathsf T}\mathsf M_kv_j$
a sum of squares. The other part of the full kernel sum is
$2(\sum_i F_i n_i)\cdot(\sum_i \psi(r_i)n_i)=0$. For velocities $D_i n_i$ fixed at the current configuration,
holding the centre still, the derivative of the centre bond is $12\psi(r_i)D_i$.
The derivative of the shell pair is exactly the term in braces times
$2V'(Q)$. Consequently
\[
 \E-\Ico=\sum_{i<j} \mathcal S_{ij}
             +\tfrac12\sum_{i,j}K_{ij}(n_i\cdot n_j)
          \ \ge\ \sum_{i<j} \mathcal S_{ij}.
 \tag{S}\label{eq:sharp}
\]
Here both sums use shell indices only. Each $G_i$ occurs eleven times.

\textbf{The pair inequality.}
Use $v_i=v(r_i)$ where $v(x)=(1,6(x-1),36(x-1)^2)^{\mathsf T}$.
For the rational data in \texttt{shell/tilted.json}, the verification below
proves $\mathcal S_{ij}\ge0$ on $[0.84,1.4]^2\times[-1,1]$ with $Q\ge0.68$.
Its only zeros have $x=z=1$ and $t\in\{-1,\pm1/\sqrt5\}$.

\textbf{Certificate for the pair inequality.}
The verifier \texttt{shell/tilted.py} reads rational strings in row-major
order. It checks symmetry and zero rows at zero diagonals, then all leading
principal minors on the remaining indices for strict positivity.
Choose a positive integer $N$ clearing rational denominators in
\[
 \mathcal P(x,z,t)=N\, x^{13}z^{13}Q^7 \mathcal S_{ij},
\]
where only positive factors were used on
the target domain. The program verifies exchange
symmetry, and the divisibilities
\[
 (1+t)(5t^2-1)^2\mid \mathcal P(1,1,t),\qquad
 (1+t)(5t^2-1)\mid \mathcal P_x(1,1,t).
\]
Thus all three stated nodes give equality and vanishing radial derivatives.
At the two interior nodes the angular derivative also vanishes.

\textbf{Containing the zeros.}
Translate the polynomial to $(1,1,b)$ for $b=-1,\pm0.4472135955$.
Test boxes of common half-width $2^{-k}$, $6\le k\le22$, checking inclusion
of the intended exact node by squaring. For each Hessian entry, the sum of
the absolute nonconstant coefficients times the half-width raised to
their total degrees bounds the change from the central value. Subtract
the row sums of these errors from the diagonal of the central Hessian.
Positive leading minors certify strict convexity throughout, by
$2|ab|\le a^2+b^2$. At $-1$ use only the two radial variables for the
Hessian and verify $\mathcal P_t>0$ throughout the box by the same coefficient
estimate. This proves positivity off the nodes within those boxes.

\textbf{Covering the rest.}
Convert the tensor of coefficients to Bernstein form over each initial
box. The angular halves meet at zero. Both radial
intervals split at $1.12$, with exchange symmetry reducing the cases.
The degree-$n$ Bernstein coefficient at index $j$ of $x^i$ on $[a,b]$ is
\[
 \binom ni^{-1}\sum_{k=0}^i \binom jk\binom{n-j}{i-k}a^{i-k}b^k .
\]
Use the least positive denominator clearing the polynomial.
For each variable let $q_*$ be the least common denominator of its
two endpoints. Scale its transformation by
$q_*^n\operatorname{lcm}_{0\le i\le n}\binom ni$ and use the product
of the three scales. If $m$ is the largest absolute integer
coefficient, the least integer $s\ge0$ with $m<2^{61+s}$ suffices
to represent lower bounds in signed 64-bit arithmetic. Dividing by
$2^s$ and rounding down gives absolute values at most $2^{61}$.
Subdivision uses midpoint de Casteljau on the longest axis (first in
$x,z,t$ order on ties). An arithmetic right shift rounds each average
down, preserving the lower bounds. Each sum before shifting has
absolute value at most $2^{62}$. A box passes if all coefficients
are positive, the box lies in a verified node region, or $Q$ is below
its floor throughout. For the last test separate convexity puts the
maximum at the lowest $t$ and a radial corner. An unresolved box
at depth 68 fails verification.
The exact rational inputs are reproduced in \Cref{app:data}.

\textbf{Equality.}
Since $\E\le\Ih$ and every $\mathcal S_{ij}\ge0$, \eqref{eq:sharp} forces
every $\mathcal S_{ij}$ to vanish. Thus every pair is a node, every $r_i=1$
and the twelve directions are distinct. Let $p$ count unordered antipodal pairs.
The Gram matrix of the twelve unit directions has trace 12 and rank
at most three, so $12+2p+(132-2p)/5\ge48$. This gives $p\ge6$.
Each direction has at most one antipode, so there are six disjoint pairs.
Select one vector per line. Its Gram matrix has the form $I+S/\sqrt5$
with zero-diagonal sign matrix $S$. This Gram matrix $G$ satisfies
$\operatorname{tr}G=6$ and $\operatorname{tr}(G^2)=12$. Equality in
Cauchy--Schwarz forces rank three and all three nonzero eigenvalues
equal to two, so $S^2=5I$. Switch signs to
make the first row positive off the diagonal. Orthogonality to that row
leaves two positive entries per row in the remaining five vertices.
They form a five-cycle, unique up to relabelling. The icosahedron realizes
this Gram matrix, which determines the configuration up to an orthogonal map.
\end{proof}

\section{Returning from the centroid to an atom}\label{sec:return}
Return to pair-minimum units. The centre of mass need not be occupied.
Keeping its defining equation allows us to locate an atom to which
\Cref{lem:sharp} applies. \Cref{fig:centroid} illustrates
the two tests that identify this atom.

\begin{figure}[htbp]
\centering
\includegraphics[width=\linewidth]{output/figures/centroid.png}
\caption{Two origins in pair-minimum units. The first two panels
show the same perturbed trial in orthographic projection. The atom
$P$ lies within $0.2$ of the centroid $c$, but $PF$ crosses the
sphere of radius $1.349$ about $P$. The proof excludes such a spoke
under the hypotheses below. The last panel shows the trial from
\Cref{sec:scale}. The drawings illustrate the tests only.
Distances are measured in three dimensions.}
\label{fig:centroid}
\end{figure}

\begin{lemma}\label{lem:centroid}
For a stationary thirteen-atom configuration whose greatest distance
from its centroid is at most $2.2$, energy at most $\Ih$ forces
the trial orbit.
\end{lemma}
\begin{proof}
Suppose $\E\le\Ico$. By \Cref{lem:floor} all distances exceed
$0.8152$. We will find a single atom with all twelve partners
strictly closer than $1.349$ in pair-minimum units.
Take the centroid as origin, writing the points as $r_i n_i$ with
$|n_i|=1$. At radius zero choose any one unit direction and keep
it throughout. A new identity holds at each label, even there,
\[
 \sum_{j\ne i}(r_j n_i\cdot n_j+r_i/12)=0.
\]
It follows by dotting $\sum_j r_j n_j=0$ with $n_i$. In particular
we may multiply this identity by a different coefficient at every
radius.

Use new six-dimensional vectors $v_i$, ten symmetric positive definite
matrices $\mathsf M_k$ and columns $f,u$. Write
$F_i=v_i^{\mathsf T} f$, $D_i=v_i^{\mathsf T}u$ and
$K_{ij}(t)=\sum_{k=0}^9P_k(t)v_i^{\mathsf T} \mathsf M_k v_j$.
For $x=r_i$, $z=r_j$, $t=n_i\cdot n_j$, $Q=x^2+z^2-2xzt$, put
\begin{align*}
 \mathcal C_{ij}={}&W(Q)+2W'(Q)\{(x-zt)D_i+(z-xt)D_j\}
 -\Ico/78\\
 &-K_{ij}(t)-[K_{ii}(1)+K_{jj}(1)]/24\\
 &-F_i(zt+x/12)-F_j(xt+z/12).
\end{align*}
Each diagonal term occurs twelve times. Stationarity for the velocities
$D_i n_i$ and the centroid identity thus give
\[
 \sum_{i<j}\mathcal C_{ij}=\E-\Ico-\tfrac12\sum_{i,j}K_{ij}(n_i\cdot n_j)\le\E-\Ico
\]
by the addition formula. The velocities $D_i n_i$ need only
be defined at the given positions. No differentiation of a unit
direction at zero is involved.

\textbf{All centroid radii exceed $0.2$.}
For $l=0.2$ use $a=(2x-l-2.2)/(2.2-l)$ and take
$v_i=(1,a,\dots,a^5)^{\mathsf T}$. The annulus record gives $\mathcal C_{ij}>0$
for all pairs, a contradiction.

\textbf{Some centroid radius is at most $0.2$.}
Only one can be this small by separation. The other twelve radii belong
to $[0.6152,2.2]$. Mark this atom and let $m$ be its number of spokes of length at
least $1.349$. Our aim is to obtain a contradiction as soon as $m\ge1$.
To see how a sum over pairs can detect a single such spoke, assign
each spoke an indicator $b$ of being long. Subtracting $1/12$ from
each indicator gives total $m-1$. Any nonnegative weight depending
only on the marked radius $z$ keeps this total nonnegative when
$m\ge1$. We can also add $H_i$ to the lower bound for each of the
eleven ordinary pairs at $i$ and subtract $11H_i$ on its spoke.

Use the same affine coordinate $a$ with $l=0.6152$,
setting
\[
 v_i=(1,a,a^2,a^3,0,0)^{\mathsf T},\qquad H_i=(1,a,a^2,a^3)h
\]
on those twelve. At the central atom of radius $z$ take
\[
 v_j=(0,0,0,0,1,10z-1)^{\mathsf T},\qquad \omega(z)=p_0+5p_1 z .
\]
The marked record has $p_0,p_1\ge0$. The linear correction
$5p_1z$ is at most $1.33\cdot10^{-7}$. We retain it because setting
$p_1=0$ would increase the required lower bound on every uncharged
spoke with $z>0$. Use the same record on every pair. The
verified inequalities are
\[
 \mathcal C_{ij}>
 \begin{cases}
 H_i+H_j & i,j\ \text{both ordinary},\\
 -11H_i+(b-1/12)\omega(z) & j\ \text{central}.
 \end{cases}
\]
In the mixed case take $b=1$ for distances at least $1.349$ and
$b=0$ otherwise. Each ordinary atom contributes its $H_i$ eleven
times and its $-11H_i$ once. The twelve mixed pairs therefore leave
$(m-1)\omega(z)$ after cancellation.
If $m\ge1$ this is nonnegative, so summation would give
$\E>\Ico$. Consequently $m=0$. All twelve distances from the marked
atom are below $1.349<1.4\rr$, and \Cref{lem:sharp} gives
the claimed orbit.

\textbf{Verification.}
The program \texttt{local/global\_radius.py} reads the upper
triangles of the ten matrices by rows and the vectors $u,f$ in
each record of \texttt{local/global\_radius.json}, with $h,p$ in
the second. It divides the integers by $10^9$, checks positive
leading minors, clears $Q^7$ and applies the tensor Bernstein test
of \Cref{sec:sharp} over the full radial intervals and both
closed cosine halves. The annulus, ordinary and mixed ($b=0$)
tests use $Q\ge0.8152^2$. The mixed test with $b=0$ needs no upper
cutoff. The fourth test, for $b=1$, uses $Q\ge1.349^2$.
\end{proof}

\begin{proof}[Proof of \Cref{th:global}]
By \Cref{sec:scale} the infimum is attained and is at most
$\Ih$. Every minimizer is stationary. \Cref{lem:projection}
puts it in the domain of \Cref{lem:centroid}, so it is congruent
to the trial. Its energy is therefore $\Ih$. Any configuration
attaining this energy is itself a minimizer, proving uniqueness.
\end{proof}

\subsection*{Verification of the global comparison}
The first calculation in \Cref{tab:replay} computes the trial scale and
energy from the four pair orbits and checks the Fourier bounds,
deletion margins, projection cover and both polynomial
comparisons. The transfer of units uses the strict rational comparisons
\[
 0.8152^6\rr^{-6}>0.84^6>0.68^3,\qquad
 1.349^6\rr^{-6}<1.3997^6<1.4^6.
\]
The file \texttt{exact/lj13.json} records the claim, dependencies,
input hashes and expected counts. The replay uses the rational inputs
for the Fourier rows and the first three blocks of \Cref{app:data}.
It uses no numerical optimizer.
The finite tests certify inequalities over the indicated continuous
domains. The reinsertion geometry, the passage from stationarity
to the summed inequalities and the Gram matrix argument are analytical.

\textbf{Checking the terminal boxes.}
The file \texttt{exact/bernstein.json} gives the tensor covers of
\Crefrange{sec:sharp}{window}. Each root records its domain, degrees (array sizes
minus one), integer scale, binary shift, distance floor and contact boxes.
Each leaf gives its path, the six rational endpoints in $x,z,t$
order, the minimum of the rounded coefficient bounds and the reason
for acceptance. Lowercase $x,z,t$ denote lower halves and capitals
upper halves. Both halves must occur at every split. A checker can
therefore follow the recorded cuts without choosing an axis or a
stopping rule. A nonpositive minimum requires a separate distance
or contact test. The \texttt{leaves} stage checks
these records using the change of variables below at each root.

\textbf{A second sign check.}
The second calculation starts from the same decoded
rational data and constructs all five numerators directly in a polynomial
ring. It cancels variable denominators term by term, clears the
rational coefficients of the sum and checks
every coefficient against the first construction. For example, with
$\Lambda=D_i(x-zt)+D_j(z-xt)$ the shell pair and its variation contribute
$y^2 Q-2yQ^4+12(yQ^3-y^2)\Lambda$ after multiplication by $Q^7$.
It then checks the signs by a different calculation.
In each variable on $[a,b]$ substitute $(a+bu)/(1+u)$, $u\ge0$,
and multiply by $(1+u)^n$ for the degree $n$ in that variable.
Positive coefficients suffice on the closed interval, including
the endpoint $b$ by the leading coefficient. Apply this argument
in every variable. Bisecting the original interval corresponds to
the substitutions $u=v/(2+v)$ and $u=1+2v$, clearing the first
denominator. All coefficients are handled as arbitrary precision
integers after a common positive scaling.

Near the three sharp zeros, this check uses the same substitution
on the Hessian entries, padded to a common degree in each variable.
It tests positive definiteness of each coefficient matrix by its
leading minors. Indeed, the transformed Hessian is a sum of these
matrices with nonnegative monomial weights. On a boundary face
one uses the leading coefficients in the variables at their upper
endpoints. At $t=-1$ use the radial Hessian and test the inward
derivative separately. Both calculations share the input decoding
and matrix checks. The change of variable also explains their relation.
If $b_j$ are the Bernstein coefficients on $[a,b]$, the coefficient
of $u^j$ after substitution and clearing the denominator is
$\binom nj b_j$. The second implementation checks the assembly,
subdivision and treatment of the zeros by separate arithmetic.

\section{Isolation and geometry of the low sublevels}\label{window}
Write $I=\Ico$. The comparisons so far use stationarity. To treat
an entire energy sublevel we first locate its stationary points,
then use a local estimate to rule out any other component far
from the trial orbit. At a trial $Y$, the normal slice consists
of displacements orthogonal to the three infinitesimal translations
and three infinitesimal rotations, as in \Cref{app:local}.
We begin with a distance criterion independent of the energy. In the following lemma all lengths are in units of $\rr$.

\begin{lemma}[Unique projection without an energy hypothesis]\label{normalradius}
Whenever $\delta<1/\sqrt5$ the nearest labelled trial is unique.
Conversely, if $Y$ is a trial and $u$ is normal to its orbit with
$\|u\|<1/\sqrt5$, then $Y$ is the nearest trial to $Y+u$.
\end{lemma}
\begin{proof}
Write trials as $3$ by $13$ matrices $Y,Z$
after centring, with $YY^{\mathsf T}=ZZ^{\mathsf T}=4I_3$. Put $s=1/\sqrt5$.
Expanding the squares gives the exact identity
\[
 8\|Y-Z\|_F^2
 =\|Y^{\mathsf T}Y-Z^{\mathsf T}Z\|_F^2
   +2\|YZ^{\mathsf T}-4I_3\|_F^2 .
\]
If the centres differ, the two corresponding rows of the Gram
difference each have squared norm four. If the centres agree,
the labelled edge graph determines the Gram matrix. Around any
vertex, its five neighbours form one pentagon, the vertices at
graph distance two form the other, and the antipode is the only
vertex at graph distance three. Two different edge graphs are
both five-regular. Their symmetric difference has at least four
edges since every affected vertex loses as many edges as it gains,
and a single removed edge cannot be replaced by a distinct edge
with the same endpoints. Each changed entry differs by at least
$2s$, as an edge of inner product $s$ becomes a pair of inner
product $-s$ or $-1$, or conversely. Counting both orientations
gives squared Gram difference at least $8(2s)^2$.
Thus distinct Gram matrices force $\|Y-Z\|_F\ge2s$ in both cases.

Two centroid-matched fits within distance $s$ of a centred $X$
(with strict inequality)
therefore agree up to an orthogonal map. For one such fit $Y$ the
cross matrix $XY^{\mathsf T}=4I_3+(X-Y)Y^{\mathsf T}$ is invertible
since the perturbation has operator norm below $2s$. The best orthogonal map
maximizes its trace pairing with the cross matrix. In singular
vector coordinates this is a sum of the three diagonal entries of
an orthogonal matrix with strictly positive weights. Only the identity
maximizes that sum, giving a unique best position.
When $X=Y+u$ with $u$ normal, the centroids agree and $uY^{\mathsf T}$
is symmetric, by the translation and rotation equations. Hence the
cross matrix is positive definite and the unique maximizer is the
identity. This proves both assertions.
\end{proof}

\begin{proposition}\label{wide}
For thirteen distinct points in $\R^3$,
\[
 \Delta\ge\min\{1/50,20\delta^2\}.
\]
More precisely, for either row below and $0<\Delta\le g$, every
best alignment has $\Delta>m\delta^2$. In shell units, if $u$ is the displacement
and $d$ a trial pair vector, then $|u_i-u_j|<r$ for every pair
and $|2d\cdot(u_i-u_j)|<L$ on the spokes and icosahedral edges.
\[
 \begin{array}{c|ccc}
 g&r&L&m\\ \hline
 0.02&0.035&0.059&20\\
 0.001&0.0072&0.0122&23.8
 \end{array} \tag{W}\label{eq:pairs}
\]
On $\Delta\le1/50$ the nearest labelled trial is unique.
Moving straight toward it gives strict energy descent off the
orbit. Every stationary configuration outside the orbit has
$\E>I+1/50$.
\end{proposition}

Put $\epsilon=1/50$. We prove \Cref{wide} in stages.
The first stage uses pair-minimum units up to the point where we
choose an atom as origin. All displacements from trials are in shell units.

\subsection{Localizing stationary configurations}
For twelve unit directions with cosines $t_{ij}$, put $s=1/\sqrt5$.
Call a pair opposite if $t_{ij}<-0.715$ and ordinary otherwise. Define
the angular error
\[
 T=\sum_{\rm opposite}\frac{1+t_{ij}}4
   +\sum_{\rm ordinary}(|t_{ij}|-s)^2 .
\]
The two terms reflect the different orders of contact in the sharp
comparison. At $-1$ the residual has a one-sided linear term, whereas
the interior nodes are quadratic.

\begin{lemma}[Stationary localization]\label{lem:localization}
If $X$ is stationary and $\Delta\le\epsilon$, some atom can be taken
as origin so that the other twelve positions in shell units are
$r_i n_i$ with $|n_i|=1$, $0.91\le r_i\le1.09$ and
\[
 0.88\sum_i(r_i-1)^2+0.32T\le\Delta .
\]
\end{lemma}
\begin{proof}
\textbf{Rescaling and deletion.}
In pair-minimum units the binding throughout the sublevel exceeds
$B_*=44.3068$. The sublevel at fixed centroid is compact by the partition argument
of \Cref{sec:scale}.
Indeed, the unconditional part of \Cref{lem:floor} bounds
the binding of a separated block of twelve by $M(12)=43.74$.
Otherwise convexity bounds the internal pair count by
$\binom{11}2+1=56$, giving
limiting binding at most $0.416(56)+1.357(13)<B_*$. Collisions
are excluded since a single divergent repulsion dominates the
bounded attractions.

Now assume stationarity. The scale identity of \Cref{sec:scale} gives
$\E(\sigma X)=(2a-a^2)\E(X)$ with $\sigma=0.97$ and
$a=\sigma^{-6}<2$. For the first Fourier row of the separation
lemma, write $g_1$ for its minorant and $L_{13}$ for its sum bound.
The same polynomial test verifies
\[
 W(r^2)-g_1(r)>(2a-a^2)(I+\epsilon)-L_{13}
 \qquad(0<r\le0.8152\sigma).
\]
Thus applying the row to $\sigma X$ gives separation above
$0.8152$ in $X$. Rescaling here uses the stationary scale identity
only once.

Deleting $k=1,2$ atoms must lose more than $3k$ binding.
If the loss were at most $3k$, the cap
argument of \Cref{lem:reinsertion} applies since $B_*-3k>C(13-k)$. Each insertion preserves
separation and earns at least three. Just before the last insertion
the twelve old sites have binding above $B_*-3$. Choose three unit
contacts at that insertion. At least two of the other nine sites
must lie within $2.4$ of the inserted point. Otherwise eight are
farther than $1.4$ from every chosen contact, giving the impossible bound
\[
 B_*-3<3+M(9)+3+24\cdot2(1.4)^{-6}<B_*-3.
\]
Here the extra three allows one exceptional site against all contacts.
All insertion distances are at least one, so the final gain is at
least $3+2P(2.4)$, where
\[
 2P(2.4)=4(5/12)^6-2(5/12)^{12}>0.02087>1/50.
\]
This contradicts \Cref{th:global}.

\textbf{Two shell comparisons.}
The ordered projection test of \Cref{lem:projection} with binding
$B_*$ excludes centroid radius at least $2.2$. The four centroid
tests still pass after subtracting $\epsilon/78$ from each pair
residual of \Cref{lem:centroid} before clearing denominators.
Summing the $78$ strict inequalities now
forces $\Delta>\epsilon$ in the unmarked annulus and also in
the marked case if any spoke is at least $1.349$. Thus some atom has all spokes shorter than
$1.349$. Use it as origin and switch to shell units. In the notation
of \Cref{sec:sharp}, $r_i\in[0.84,1.4]$, $t_{ij}=n_i\cdot n_j$ and
$Q\ge0.68$. Equation \eqref{eq:sharp} bounds the sum of the $66$ residuals
by $\Delta$ for each of the following kernels separately.

For the original kernel $\mathcal S_{ij}\ge0$. If one radius is in
$[0.84,0.91]$ or $[1.09,1.4]$, then $\mathcal S_{ij}>1/440$.
The Bernstein test subtracts $1/440$ and covers both cosine halves
with the other radius in $[0.84,1.4]$. The eleven incident pairs
would contribute more than $11/440=1/40>\epsilon$. Hence both radii
lie in $[0.91,1.09]$.

Now use the degree-nine kernel in \Cref{app:data} and
\texttt{shell/window\_kernel.json}, with the same basis and
positive semidefinite block checks as in \Cref{sec:sharp}. The first
kernel has served to restrict the radii. We now use the entire
excess budget again with the new kernel, whose residual satisfies
\[
 \mathcal S_{ij}-0.08\big((x-1)^2+(z-1)^2\big)
 \ \ge\ 0.32\begin{cases}
 (1+t)/4 &\text{opposite},\\
 (|t|-s)^2 &\text{ordinary}.
 \end{cases}
\]
Indeed on $[-1,-0.715]$ subtract the stated right side. On
$[-0.715,0]$ and $[0,1]$ multiply the left side by
$(0.4472+|t|)^2$ and subtract $0.32(t^2-1/5)^2$.
This suffices since $0.4472<s$. \Cref{tab:replay} records
the counts for the three closed intervals in this order.

\textbf{Verification near the zeros.}
After clearing positive denominators as in \Cref{sec:sharp}, at
$x=z=1$ the ordinary polynomials are divisible by $(5t^2-1)^2$,
their first radial derivatives by $5t^2-1$. For the opposite
polynomial the factor $1+t$ divides both value and radial derivatives.
Use cubes of half-width $2^{-14}$ about $(1,1,c)$ with
$c=-1,-0.4472135955,0.4472135955$ respectively. Each contains
its designated zero. Bound each Hessian entry's variation by the
sum of absolute nonconstant translated coefficients weighted by the
half-width to their total degree. Subtract the row sums of these
bounds from the central diagonal and check positive leading minors.
At $-1$ use the radial Hessian only and check strict positivity of
the $t$ derivative throughout the cube by the same coefficient bound.
Convexity at the exact nodes and the remaining Bernstein covers
prove the inequalities, including at the band boundaries.

Summing the new inequality counts each radial square eleven
times and gives the assertion by \eqref{eq:sharp}.
\end{proof}

\subsection{Recovering one labelling and one orientation}
The preceding lemma gives $T\le1/16$. We first show that this
single bound determines the combinatorial structure of the shell.

\begin{lemma}[Rounding the Gram matrix]\label{lem:rounding}
Let $G$ be the Gram matrix of twelve unit vectors in $\R^3$ with
$T\le1/16$. Form $H$ by keeping the diagonal, replacing opposite
entries by $-1$ and ordinary off-diagonal entries by
$\operatorname{sign}(t_{ij})s$. Then $H$ is the Gram matrix of a
regular unit icosahedron in some labelling, and $\|G-H\|_F^2\le2T$.
\end{lemma}
\begin{proof}
\textbf{Opposite pairs form a matching.}
Each term of $T$ is nonnegative. For an opposite pair put $u=1+t$.
Its contribution $u/4$ is at most $T\le1/16$, so $0\le u\le1/4$.
In particular $u^2\le u/4$. For an ordinary pair the error
$\big||t|-s\big|$ is at most $1/4$, so $|t|\ge s-1/4>0$.

Suppose two opposite pairs share a direction $n$, with other
directions $a,b$ and defects $u,v$. The remaining budget is
$\beta=1/16-(u+v)/4$. Since $|a+n|^2=2u$ and $|b+n|^2=2v$,
\[
 |a-b|\le\sqrt{2u}+\sqrt{2v},\qquad
 a\cdot b\ge1-2(u+v)=1/2+8\beta .
\]
Thus $a,b$ form an ordinary pair. Its contribution to $T$ implies
$a\cdot b\le s+\sqrt\beta$. These inequalities contradict
$\sqrt\beta-8\beta\le1/32<1/2-s$, where the first bound follows
by completing the square in $\sqrt\beta$.

\textbf{Signs across an opposite pair.}
Let $a,b$ now form an opposite pair of defect $u$. For any third
direction $n$, both $a\cdot n$ and $b\cdot n$ are ordinary.
Write $e_1,e_2$ for the absolute errors of their magnitudes from $s$.
If both had the same sign, then
\[
 2s\le |(a+b)\cdot n|+e_1+e_2
 \le \sqrt{2u}+e_1+e_2
 \le\sqrt{10}\sqrt{u/4+e_1^2+e_2^2}
 \le\sqrt{10T}<2s .
\]
Here Cauchy--Schwarz uses the weights $(\sqrt8,1,1)$.
Consequently the corresponding rows of $H$ are negatives of
one another, including the two entries on the pair itself.

\textbf{Four representatives.}
Choose one direction from each opposite pair and keep every
singleton. All edges between representatives are ordinary.
In $G-H$ each unordered pair contributes twice its squared error.
The bound $u^2\le u/4$ above therefore gives
$\|G-H\|_F^2\le2T\le1/8$.
For any four representatives let $E$ be the corresponding principal
block of $G-H$. It has trace zero. If $\lambda$ is any eigenvalue,
the other three sum to $-\lambda$, so
\[
 \lambda^2\le3(\|E\|_F^2-\lambda^2),\qquad
 \|E\|_{\rm op}\le\sqrt{3/32}<\min\{1-s,3s-1\}.
\]
Changing signs of representatives conjugates both blocks by the
same diagonal sign matrix and preserves this estimate.

If all six rounded signs were positive, the rounded block would be
$(1-s)I_4+s\mathbf1\mathbf1^{\mathsf T}$. Its least eigenvalue
$1-s$ exceeds the error bound, so the actual Gram block would have
rank four. If all were negative, the rounded block would have
eigenvalue $1-3s$ on $\mathbf1$. The actual block would still be
negative in that direction. Both cases are impossible for vectors
in $\R^3$.

\textbf{Recovering the shell.}
There are at least six representatives. Switch signs so that the
first representative has positive inner product with all the others.
Among the remaining vertices a positive triangle would complete
an all-positive four-set with the first vertex. A negative triangle
would give an all-negative four-set after reversing the first vertex.

At any remaining vertex three neighbours of one sign would have
to be joined pairwise by the other sign, again a forbidden triangle.
Thus each vertex has at most two neighbours of each sign and at most
five vertices remain. There were exactly six representatives.
All twelve directions must therefore be paired. On the last five
vertices every positive degree is two, so the positive edges form
a five-cycle. This is the sign pattern of \Cref{lem:sharp}.
Restoring the negative rows and columns gives the whole
icosahedral Gram matrix. Each sign switch just exchanges the two
labels of its pair.
\end{proof}

\begin{lemma}[Common alignment]\label{lem:alignment}
Under the hypotheses of \Cref{lem:localization},
$\delta<0.151$.
\end{lemma}
\begin{proof}
Use the directions from \Cref{lem:localization} as the columns
of $U$. By \Cref{lem:rounding}, $G=U^{\mathsf T}U$ is within
$\eta=\|G-H\|_F\le\sqrt{2T}$ of an icosahedral Gram matrix.
Write $H=V^{\mathsf T}V$ with $VV^{\mathsf T}=4I_3$, and set
$\Pi=H/4$, $U_\parallel=U\Pi$, $U_\perp=U(I_{12}-\Pi)$. The diagonal and off-diagonal
blocks relative to this orthogonal projection give
\[
 \eta^2=\|U_\parallel^{\mathsf T}U_\parallel-H\|_F^2
       +2\|U_\parallel^{\mathsf T}U_\perp\|_F^2+\|U_\perp^{\mathsf T}U_\perp\|_F^2 .
\]
On the range of $\Pi$ the three singular values $\sigma_i$ of $U_\parallel$
are at least $\sqrt{4-\eta}$. Both $U_\parallel$ and $V$ vanish on the
orthogonal complement. In singular vector coordinates on that range,
$V$ is twice an isometry, so some $O\in O(3)$ gives
\[
 \|U_\parallel-OV\|_F^2=\sum_i(\sigma_i-2)^2
 \le\frac{\|U_\parallel^{\mathsf T}U_\parallel-H\|_F^2}{2(4-\eta)}.
\]
Indeed $(\sigma_i+2)^2\ge2(4-\eta)$. Also
$\|U_\parallel^{\mathsf T}U_\perp\|_F^2\ge(4-\eta)\|U_\perp\|_F^2$.
Adding the orthogonal parts yields
$\|U-OV\|_F^2\le\eta^2/[2(4-\eta)]$.
Since $\eta<0.36$, the right side is at most $T/3.64$.
Match the distinguished atom to the origin and write $v_i$ for
the columns of $V$.
Use the exact identity
$|xn-Ov|^2=(x-1)^2+x|n-Ov|^2$ for unit $n,v$. We obtain
\[
 \delta^2\le\sum_i(r_i-1)^2+\frac{1.09}{3.64}T
 \le\max\left\{\frac1{0.88},\frac{1.09}{3.64\cdot0.32}\right\}
 \Delta\le\frac{0.02}{0.88}=\frac1{44}<0.151^2 .
\]
\end{proof}

\subsection{From stationary points to the whole sublevel}
We now use compactness to remove the stationarity hypothesis. A
configuration outside a sufficiently large normal neighbourhood
would force a stationary point there, provided the boundary costs
more than the energy available.

\begin{lemma}[Entry into the normal ball]\label{lem:entry}
Every configuration with $\Delta\le\epsilon$ has $\delta\le0.04$.
\end{lemma}
\begin{proof}
For a displacement $u$ in the normal slice at a trial $Y$, \Cref{app:local}
gives $\Delta(Y+u)\ge m\|u\|^2$ for $\|u\|\le\rho$ with the
following exact matrix checks.
\[
 \begin{array}{c|rrrrrrr}
 \rho&0.19&0.15&0.10&0.07&0.05&0.045&0.04\\
 m&1&2&5&8&12&13&15
 \end{array}
\]
A best alignment always has $u$ in this slice. The fixed-centroid sublevel is compact by the partition estimate
in the proof of \Cref{lem:localization}. If it met $\delta\ge0.19$, minimize on that compact
intersection. The first column excludes the boundary since
$0.19^2>\epsilon$. Near the minimizer the distance is still greater
than $0.19$. Any improvement would remain in the sublevel and
could be translated back to the fixed centroid. Hence the minimizer
is a local minimum without constraints.
This contradicts \Cref{lem:alignment}. Each next
radius has square at least $\epsilon/m$ for the preceding column,
so every configuration in the sublevel has $\delta\le0.04$.
\end{proof}

\begin{lemma}[Radial monotonicity]\label{lem:descent}
At any trial $Y$, for every normal displacement $u$ with
$\|u\|\le0.04$, in shell units,
\[
 \nabla\E(Y+u)\cdot u\ge8\|u\|^2 .
\]
\end{lemma}
\begin{proof}
For a trial difference $d$ and
displacement difference $w$, set $p=|d|^2$, $\ell=2d\cdot w$,
$v=|w|^2$, $t=\ell+v$. We have $v\le 2(0.04)^2<h^2$, $h=0.06$.
Write $V(q)=y^2q^{-6}-2yq^{-3}$, $y=\rr^{-6}$ and
$\gamma =(V'(p+t)-V'(p))/t$, with the continuous value at zero.
Subtracting the trial derivative leaves
\[
 V'(p+t)(\ell+2v)-V'(p)\ell
 =2V'(p)v+\gamma (\ell^2+3\ell v+2v^2).
\]
Let $A v+B\ell^2$ be the pair minorant of \Cref{app:local}
at $\rho=0.12$, after subtracting the linear term.
We bound this derivative difference below by $2Av+2B\ell^2$.

For rational enclosures $a_0\le\sqrt p\le b_0$ as in \Cref{app:local},
take $q_-=(a_0-h)^2$, $q_+=(b_0+h)^2$. Throughout this interval
$V'''$ has constant sign, checked by comparing $5q^3$ with $14y$.
Thus $\gamma =\int_0^1 V''(p+st)\,ds$ lies between the endpoint secants.
The desired comparison is affine in $\gamma $, so check each endpoint.
The exact inequalities are
\[
 V'(p)>A,\qquad \gamma >2B,\qquad
 2(V'(p)-A)+h^2\left(2\gamma -\frac{9\gamma ^2}{4(\gamma -2B)}\right)>0 .
\]
Completing the square in $\ell$ and using $0\le v\le h^2$ proves
the comparison. Summing cancels the trial gradient and gives twice
the quadratic form for $\rho=0.12$, whose lower coefficient
is $4$ by the same matrix test. This proves the claim.
\end{proof}

\subsection{Controlling individual pairs}
\begin{proof}[Proof of \Cref{wide}]
By \Cref{lem:entry,normalradius} each configuration
in the sublevel has a unique nearest trial $Y$. Write it as $Y+u$.
For $0<\tau\le1$, $\tau u$ belongs to the same normal ball.
\Cref{lem:descent} gives
\[
 \frac{d}{d\tau}\E(Y+\tau u)\ge8\tau\|u\|^2.
\]
Thus energy decreases strictly toward the trial off the orbit,
and there is no other stationary configuration in the sublevel.

\textbf{A first exit for individual pairs.}
Fix a row of \eqref{eq:pairs}. On the segment $Y+\tau u$ from the nearest
trial to a configuration with $\Delta\le g$, the excess stays at
most $g$. Until and including a first equality impose simultaneously
\[
 v=|w|^2\le r^2\quad\text{for all pairs},\qquad
 |\ell|=|2d\cdot w|\le L\quad\text{for short pairs},
\]
where $w$ is the displacement difference at the current point.
Here and below short means a spoke or edge. Write $p=|d|^2$,
$V(q)=\rr^{-12}q^{-6}-2\rr^{-6}q^{-3}$, and use $c,c_0,a_0,b_0$
from \Cref{app:local}. For short pairs set $U=p+L+r^2$ and let $a_U$
be the lower bound on $\sqrt U$ from the same integer square-root
rule. For long pairs put $p_-=(a_0-r)^2$. Take
\[
 B=\begin{cases}
 c(U-p)(1+a_U/b_0)^2/4&\text{short},\\
 c(p_{-}-p)&\text{long},
 \end{cases}
 \qquad A=V'(p)-r^2\frac{Bc_0}{c_0-B}.
\]
Indeed $p+\ell+v\le U$ on the short branch and
$p+\ell+v\ge p_-$ on the long branch. The first coefficient rounds
a positive factor down. The monotonicity checks and signs
$B<c_0$, $Bc_0>0$ in \eqref{eq:minorant} still hold. Using $v^2\le r^2v$
and cancelling the linear terms gives
$\Delta\ge Q(u')=\sum_{i<j}(Av+B\ell^2)$ at $u'=\tau u$.

For each row the seven strict comparisons on the normal slice
away from zero are
\[
 \begin{aligned}
 Q(u')&>m\|u'\|^2,\\
 Q(u')&>g\,v/r^2 &&\text{for each type},\\
 Q(u')&>g\,\ell^2/L^2 &&\text{for each short type}.
 \end{aligned}
\]
One representative suffices per type. The icosahedral group is
transitive on vertices and the rotations fixing a vertex cycle
each of the two pentagons. For each difference of forms add
$10^4$ times the squared coordinate norms of the two slice equations
and use the rational matrix enclosures and positive pivot test of
\Cref{app:local}. The added terms vanish on the slice.
At a first equality some comparison would imply $\Delta>g$.
Hence all bounds persist through $\tau=1$ and the first comparison
proves \eqref{eq:pairs}. The global truncation follows immediately.
\end{proof}

\begin{proof}[Proof of \Cref{th:sublevel}]
The nearest trial depends continuously on the configuration by
compactness after centring and uniqueness. It commutes with the
symmetries. Hence $(1-t)X+t\pi_*(X)$, where $\pi_*(X)$ is this nearest
trial, gives the required retraction by strict descent. The quotient
by isometries and permutations is therefore contractible.
At a centred trial the normal space within centred configurations
has dimension $39-3-3=33$, since the trial spans $\R^3$.
For each unit normal $a$ the function $\Delta(Y+ta)$ increases
strictly from zero to at least $15(0.04)^2>e$ at $t=0.04$.
The unique radius $R(Y,a)$ giving value $e$ depends continuously
on $(Y,a)$ by compactness of the radius interval and uniqueness.
It is invariant under simultaneous orthogonal maps and relabellings.
Map the unit disk by $(Y,sa)\mapsto Y+sR(Y,a)a$ for $0\le s\le1$.
This is continuous even at the zero section. The identification
of the nearest trial proves injectivity and the normal ball
bound proves surjectivity. Compactness gives a homeomorphism.
The group acts transitively on the base, so the quotient is one
fibre modulo its stabilizer. Each orthogonal symmetry of the trial
specifies exactly one compensating permutation, identifying that
stabilizer with the full icosahedral group.
\end{proof}

\section{The best stability coefficient and its initial slope}\label{modulus}
We ask which displacements cost the least energy per unit squared
distance. There are two issues. On a fixed window we need a bound
valid for every direction, including mixtures of modes. As the
window shrinks, the quadratic term leaves a five-dimensional choice
of lowest modes. We must go to fourth order to distinguish them.

\subsection{The infinitesimal bound}
We first locate the lowest normal eigenvalue. This will prevent a
sequence approaching either proposed lower bound in \eqref{eq:windows} from
converging to the trial.

\begin{lemma}\label{inertia}
The sharp infinitesimal coefficient satisfies
\[
 24.9605999<
 m_*:=\lim_{\rho\downarrow0}\inf_{0<\delta(X)\le\rho}
 \frac{\Delta(X)}{\delta(X)^2}
 <24.9606000 .
\]
In particular no positive energy window permits coefficient $25$.
\end{lemma}
\begin{proof}
Taylor expansion in the normal slice gives the quadratic term
$Q_0=\sum_{i<j}(V'(p)v+c_0\ell^2)$ with a uniform cubic remainder
by symmetry and smoothness near the trial. Every sufficiently
small normal displacement realizes its norm as $\delta$, by the
identification above. Thus $m_*$ is the smallest eigenvalue of
the half Hessian on the normal slice in the physical metric.
The six rigid directions lie in its full kernel by invariance
and stationarity. For $\xi$ equal to either displayed endpoint,
the forms $Q_0-\xi\|u\|^2$ on all $39$ coordinates have
respectively $6$ and $11$ negative pivots and no zero pivots.
These counts use symmetric elimination directly in
$\mathbb Q(\sqrt5)$ with the \Cref{app:local} metric. Inertia gives both
strict bounds. Along a minimizing normal direction the energy
excess is positive and tends to zero, proving the last assertion.
\end{proof}

\subsection{Lower bounds on the two finite windows}
The antipodal symmetry of the trial separates the displacements
into two parts. The cubic term vanishes on one part. Keeping its
interaction with the other part gives a stronger estimate than
bounding the absolute value of each cubic separately.

\begin{proof}[Proof of \Cref{th:stability} and the lower bounds in \eqref{eq:windows}]
Fix a row of \eqref{eq:windows}, write $m=m_-$ and put $d_0=e/m$. Use a nearest
trial $Y$ and displacement $u$. By \Cref{wide}, $\|u\|=\delta\le0.04$.
The segment $Y+\tau u$ stays in the same energy window, the
nearest trial stays $Y$, and the pair limits $r,L$ of \eqref{eq:pairs}
hold throughout. It suffices to prove
$\Delta>m\|u\|^2$ for nonzero such displacements with
$\|u\|^2\le d_0$. Indeed a first crossing of $\|u\|^2=d_0$
would then cost more than $e$.

Split the displacements as $u=y+z$ according to the antipodal
permutation of the trial, which fixes the centre.
Thus $y_{-i}=y_i$ and $z_{-i}=-z_i$. Both parts are normal.
For one pair write $p=|d|^2$ for the squared trial length and
$w=w_y+w_z$ for the displacement difference. Put
$\ell=2d\cdot w$, $v=|w|^2$, and use subscripts for the
corresponding quantities of either part. The antipodal pair
bounds give $|w_z|\le r$ and $|\ell_z|\le L$ on short pairs.

For $V(q)=a^2q^{-6}-2aq^{-3}$, $a=\rr^{-6}$, put
\[
 c=21a^2p^{-8}-12ap^{-5},\qquad k=56a^2p^{-9}-20ap^{-6}.
\]
On each short pair $k>0$, $c>k(3L+r^2)$ and
$5(p+L+r^2)^3<21a$. Hence $V^{(4)}>0$ throughout the
relevant interval. Taylor expansion to order three in $\ell+v$ gives
\[
 V(p+\ell+v)-V(p)-V'(p)\ell
 \ \ge\ V'(p)v+(c-3kr^2)\ell^2+2c\ell v-k\ell^3 .
\]
Indeed the omitted terms include
$(c-3k\ell-kv)v^2\ge0$ and the slack from $v\le r^2$.
For long pairs keep $Av+B\ell^2$ from \Cref{wide}. The full linear sum
vanishes. Pairing antipodal images sends
$(\ell_y,\ell_z,w_y,w_z)$ to $(-\ell_y,\ell_z,w_y,-w_z)$.
Thus quadratic cross terms cancel, and the short-pair cubic sum
retains only the pure $z$ term and a term linear in $z$, giving
\[
 \sum_{\rm short}\left[
 2c\ell_z v_z-k\ell_z^3+
 \ell_z(2c v_y-3k\ell_y^2)+4c\ell_y\,w_y\cdot w_z\right].
\]
The pure term is at least
$-kL\ell_z^2-c^2r^2v_z/(kL)$.
For $\ell_z\ge0$ drop the first positive term and use $\ell_z\le L$.
For $\ell_z<0$ drop the positive cube and complete the square.

\textbf{The matrix test.}
Use the pentagon basis of \Cref{app:local}, with
metric $G_0=\operatorname{diag}(1,\sin^2(2\pi/5),1)$.
Represent $y$ by the six differences from its central displacement
and $z$ by the six values on the same representatives. Denote the
two coordinate columns by $b,h\in\R^{18}$. Centring gives
\[
 \|y\|^2=b^{\mathsf T}M_y b,\qquad
 M_y=(2I_6-4\mathbf1\mathbf1^{\mathsf T}/13)\otimes G_0,
 \qquad \|z\|^2=2h^{\mathsf T}(I_6\otimes G_0)h .
\]
After subtracting $m\|u\|^2$ the derived lower bound is
\[
 b^{\mathsf T}P b+h^{\mathsf T}R h+h^{\mathsf T}G(b\otimes b).
\]
Here $P,R$ collect the respective quadratic terms above, including
the pure cubic estimate in $R$. Add to $R$ the form
$10^4|\sum_i Y_i\times z_i|^2$ in coordinate triples, summing
only over the six representatives. This vanishes on the normal
slice. The rows of $G$ are the symmetric coefficient matrices
of the mixed term, written in row order.

Define $K=(M_y\otimes P+P\otimes M_y)/2$. The certificate verifies
$P>0$ and
\[
 \begin{pmatrix} R&G\\ G^{\mathsf T}&4K/d_0\end{pmatrix}>0 .
 \tag{T}\label{eq:parity}
\]
Evaluate \eqref{eq:parity} at $(h,(b\otimes b)/2)$. The last quadratic term is
$\|y\|^2 b^{\mathsf T}P b/d_0\le b^{\mathsf T}P b$,
so this proves the required strict inequality.
The ratio has limiting infimum greater than $m$ at zero by \Cref{inertia}.
Compactness after centring therefore makes the infimum strictly
greater than $m$ as well. This gives both strengthened coefficients
in \Cref{th:stability}. Outside the larger sublevel the
truncated estimate is immediate, and \Cref{wide} gives
the remaining conclusions of that theorem.

\textbf{Checking \eqref{eq:parity}.}
The program \texttt{exact/parity.py} encloses every entry in
$\mathbb Q(\sqrt5)$ within $10^{-12}$ of a rational rounding.
Subtract $18\cdot10^{-12}I$ from each rounded square input
$M_y,P,R$ to get lower matrices $\bar M_y,\bar P,\bar R$.
Exact positive pivots give $\bar M_y>0.1I$ and $\bar P>0.01I$.
Tensor products preserve the lower bounds here since both factors
are positive. For the rectangular block the Frobenius error
is at most $\sqrt{18\cdot324}\,10^{-12}<10^{-8}$.
Consequently a lower block matrix has diagonal blocks
$A_{\rm T}=\bar R-10^{-8}I$ and $B_{\rm T}=4\bar K/d_0-10^{-8}I>10^{-3}I$
and off-diagonal block $J$ equal to the rounded $G$.

A floating-point solve proposes a rational $X$ approximating
$JB_{\rm T}^{-1}$. With $U=J-XB_{\rm T}$ use the identity
\[
 JB_{\rm T}^{-1}J^{\mathsf T}
 =XJ^{\mathsf T}+UX^{\mathsf T}+UB_{\rm T}^{-1}U^{\mathsf T}.
\]
Exact rational elimination verifies
$A_{\rm T}-XJ^{\mathsf T}-UX^{\mathsf T}-1000UU^{\mathsf T}>0$.
This proves the Schur complement bound for any successful proposal.

\end{proof}

\subsection{The five lowest modes}
We now turn to \Cref{sharpmodulus}. We identify the lowest
modes, minimize over their orthogonal complement, then determine
which combination of these modes gives the least energy. The exact
evaluations used in this argument are given in
\Cref{sec:witnesses}.
Write $H$ for the half Hessian as a self-adjoint operator in
physical coordinates. For a unit vector $v$ along one of the
six vertex axes define the displacement field
\[
 S(v)_i=(n_i\cdot v)(v\times n_i),\qquad S(v)_0=0,
\]
where $n_i$ are the unit trial vertices and $0$ denotes the centre.
The field has equal displacements on opposite vertices. For the
vertical axis its restriction to the two pentagons is an infinitesimal
rotation with opposite angular velocities (\Cref{fig:twist}).

\begin{figure}[htbp]
\centering
\includegraphics[width=\linewidth]{output/figures/twist.png}
\caption{An axial field $S(v)$ on the unit trial of \Cref{app:local}.
The side view shows the two pentagons and the three fixed atoms.
Both pentagons are viewed from the upper pole in the other panels.
The arrows give the unnormalized tangent vectors in shell units.
They describe only the first-order motion.}
\label{fig:twist}
\end{figure}

The exact check below gives $HS(v)=\lambda S(v)$ for the vertical
axis, hence for all six by rotational symmetry.

These fields span five dimensions. Indeed the map on real symmetric
matrices $J\mapsto((Jn_i)\times n_i)_i$ has kernel precisely the
scalars. In its kernel all $n_i$ are eigenvectors, and any two
vertex axes are nonorthogonal. The six projectors $vv^{\mathsf T}$
form a basis since their trace Gram has diagonal one and
off-diagonal $1/5$. Their sum is $2I_3$. Thus the six fields have
exactly their sum as a relation. The inertia counts of \Cref{inertia} and
$24.9605999<\lambda<24.9606000$ leave exactly five eigenvalues
in that interval, counted with multiplicity, and only the six
rigid directions below it. Hence $\lambda=m_*$ and these fields
span the entire lowest normal eigenspace $S$.

\subsection{Eliminating the other 28 directions}
A straight displacement in a lowest mode gives the right quadratic
term but may overestimate the fourth-order cost. A displacement of
order $\rho^2$ in a stiffer direction costs order $\rho^4$ and can
lower the energy through the cubic interaction. We optimize this
correction before comparing the twists.
Let $C_j$ denote the homogeneous term of degree $j$ in the Taylor
expansion of $\Delta(Y+u)$, with $C_2(u)=\langle Hu,u\rangle$.
For $s\in S$, inversion combined with the antipodal permutation
fixes $Y$ and sends $s$ to $-s$. In particular $C_3(s)=0$.
Let $W$ be the orthogonal complement of $S$ within the normal
slice. For a unit $s\in S$ define
\[
 f(s)=C_4(s)+\min_{w\in W}
 \left\{\langle (H-\lambda I)w,w\rangle+DC_3(s)[w]\right\}.
 \tag{Q}\label{eq:quartic}
\]
The minimizer is unique and quadratic in $s$, so $f$ extends to
a homogeneous quartic.

To see why \eqref{eq:quartic} determines the first correction, minimize the ratio
on the sphere of normal radius $\rho$. For small positive $\rho$
this is exactly the problem at $\delta=\rho$ by \Cref{normalradius}
and symmetry. The ratio at a unit normal $a$ extends analytically
in signed $\rho$ to
\[
 F(\rho,a)=C_2(a)+\rho C_3(a)+\rho^2 C_4(a)+O(\rho^3).
\]
Write $a(s,b)=(1-\|b\|^2)^{1/2}s+b$ with $s$ a unit vector
in $S$ and $b\in W$, $\|b\|<1$.

\begin{lemma}[Uniform reduction to the lowest modes]\label{lem:reduction}
There are $\eta>0$ and $0<r_0<1$ such that for every $|\rho|<\eta$
and every such $s$, the function $b\mapsto F(\rho,a(s,b))$ has a
unique minimum on $\|b\|\le r_0$. Its minimizer $b(\rho,s)$ is
interior and real analytic in both variables. Every global minimizing
unit direction occurs in this way. The reduced value satisfies
\[
 F_{\rm red}(\rho,s):=F(\rho,a(s,b(\rho,s)))
 =\lambda+\rho^2 f(s)+O(\rho^4)
\]
uniformly with its first two derivatives in $s$.
\end{lemma}
\begin{proof}
Put $A=(H-\lambda I)|_W$. At $\rho=0$ the objective is exactly
$\lambda+\langle Ab,b\rangle$. Its Hessian in $b$ is $2A>0$
by the spectral gap. Fix $r_0=1/2$. Compactness gives a uniform
positive lower bound on this Hessian for all sufficiently small
$|\rho|$ on the indicated closed ball and sphere of $s$.
At $(0,s,0)$ the analytic implicit function theorem applied to
the $b$-gradient gives an interior critical point near $b=0$.
A finite cover of the sphere gives a common $\eta$, and strict
convexity makes the local solutions agree on overlaps. On the full
unit sphere the directions with $\|\operatorname{proj}_W a\|\ge r_0$
have a uniform positive gap above $\lambda$ at zero. Uniform
convergence excludes them from the global minimum after decreasing $\eta$.

Differentiate the critical point equation at zero. With
$w=\partial_\rho b(0,s)$ one obtains
\[
 2\langle Aw,h\rangle+DC_3(s)[h]=0\qquad(h\in W).
\]
Thus $w$ is the minimizer in \eqref{eq:quartic}. Substituting
$b=\rho w+O(\rho^2)$ and using $C_3(s)=0$ yields precisely
$f(s)$ as the second-order coefficient. Inversion combined with
the antipodal permutation preserves $W$ and takes $s$ to $-s$,
so the reduced value is even in $s$. Since $F(-\rho,a)=F(\rho,-a)$
it is also even in $\rho$. Analyticity on a neighbourhood of the
compact sphere gives the stated uniform remainder.
\end{proof}

\subsection{Which twists minimize the quartic?}
Index the six axes by $v_1,\ldots,v_6$. Write
$s=\sum_j x_j S(v_j)$ with $\sum_jx_j=0$.
The norm squared of $s$ is proportional to $\sum_jx_j^2$.
For example, the rotations about one vertex permute the other
five axes transitively, so the Gram of the six fields has constant
off-diagonal entries. We claim that $f$ on unit directions is
affine in
\[
 J(x)=\frac{\sum_jx_j^4}{(\sum_jx_j^2)^2}.
\]
Here is a dimension count. The proper rotations act by permuting
the six axes. The identity, the $15$ half-turns about edge midpoints,
the $20$ nonidentity face rotations and the $24$ nonidentity vertex
rotations have respective cycle types
$1^6,1^22^2,3^2,1\,5$. Indeed the vertex-axis stabilizer has
order ten and contains five half-turns reversing the axis. Counting
incidences and using edge transitivity gives two fixed axes per
half-turn. A face rotation fixes none.

On the sum-zero space the trace on quartics of a permutation with
cycle lengths $d_j$ is the coefficient of $t^4$ in
$(1-t)\prod_j(1-t^{d_j})^{-1}$. Diagonalize over $\mathbb C$,
sum the eigenvalues on monomials, and remove the constant vector.
The four traces are $70,6,-2,0$. Averaging projects onto the invariant
space, of dimension $(70+15\cdot6-20\cdot2)/60=2$.
The two independent invariants $(\sum x_j^2)^2$ and $\sum x_j^4$
therefore suffice, proving the claim since \eqref{eq:quartic} is rotation invariant.

For a single field the centred coefficients are proportional to
$(5,-1,-1,-1,-1,-1)$, giving $J=7/10$. For a difference of two
fields $J=1/2$. The exact evaluations below put the respective
values of $f$ strictly between $-381$ and $-380$, and between
$-274$ and $-273$. Thus the minimum requires the maximum of $J$.

For completeness impose $\sum x_j^2=1$. At an extremum the
coordinates are roots of $4t^3-2\alpha t-\beta=0$ by Lagrange
multipliers. If three distinct roots occur, each outer root has
positive derivative in this polynomial and hence cannot be
repeated at a maximum. Indeed a difference of equal-coordinate
directions is tangent to both constraints, and the constrained
second variation has that derivative on the diagonal. The middle
root then occurs four times and is zero by the two vanishing sums
of roots and coordinates. This gives only $J=1/2$. For two values
with multiplicities $j,6-j$, $j=1,2,3$, substitution gives
$7/10,1/4,1/6$ respectively. At the maximum every tangent vector
has zero component at the exceptional coordinate and zero sum
on the five others. The constrained second variation is strictly
negative there, since $2\alpha=4J$ and $12x_i^2=12/30$ on those
five coordinates. Thus the minima of $f$ are nondegenerate and
are exactly the twelve signed normalized axial fields.

\subsection{From radius to energy}
\begin{proof}[Proof of the small-excess assertions of \Cref{sharpmodulus}]
By \Cref{lem:reduction}, the analytic function
$(F_{\rm red}-\lambda)/\rho^2$ extends at
zero with value $f$. For sufficiently small $\rho$, its minima
must lie near the twelve directions above, with at most one critical
point in each such neighbourhood by nondegeneracy. Each axial
direction itself stays critical. The fivefold rotation about
its axis fixes only the axial line in $S$, so no nonzero tangent
gradient there is invariant. Rotations and inversion relate all
twelve choices. This proves uniqueness modulo symmetries including
the minimizing correction in $W$.

Let $\mu$ be the axial value of \eqref{eq:quartic}. The least ratio at fixed
squared distance $q$ is analytic near $q=0$ with expansion
$\lambda+\mu q+O(q^2)$. It decreases strictly for small positive
$q$, whereas the least excess $q(\lambda+\mu q+O(q^2))$ increases
strictly. By \Cref{wide} all configurations of sufficiently small excess
lie in this range. Thus the best ratio uses the largest feasible
$q$, determined by equality in the excess constraint. Analytic
inversion gives
\[
 m(e)=\lambda+(\mu/\lambda)e+O(e^2).
\]
In particular $m(e)<\lambda$ first for small $e>0$ and then
for all $e>0$ by nesting.

The value of $\mu$ computed below gives
\begin{equation}\label{eq:slope}
 -\kappa=m'(0)=-\frac{6629313411573195792988235132321}{434372110718750441121605910608}.
\end{equation}
\end{proof}

\subsection{Exact evaluations and finite upper witnesses}\label{sec:witnesses}
In the pentagon basis let $v_1$ be the upper pole and $v_2$
the first upper pentagon vertex. Use an unnormalized $s$ equal to
$\sin(2\pi/5)$ times $S(v_1)$ or $S(v_1)-S(v_2)$, with the factor
applied to the entire difference. This places every coordinate in
$\mathbb Q(\sqrt5)$. For these inputs \texttt{exact/twist.py}
checks $Hs=\lambda s$ and solves
\[
 2(H-\lambda I)w=-\nabla C_3(s).
\]
The program solves first on six opposite pairs with $w_{-i}=-w_i$
and $w_0=0$, then checks all $39$ equations, using the physical
metric on both sides. It verifies the translation and rotation
equations and orthogonality to $s$. Oddness under the antipodal
permutation gives $w\perp S$, so this is precisely the minimizer
for the unnormalized input in \eqref{eq:quartic}.

For the path $Y+t s+t^2 w$, write each squared pair length as
$p+a_1t+a_2t^2+a_3t^3+a_4t^4$. The coefficient
of $t^4$ in its pair energy is
\[
 V'(p)a_4+c(2a_1a_3+a_2^2)-3k a_1^2a_2
 +(126a^2p^{-10}-30ap^{-7})a_1^4 ,
\]
using $a,c,k$ as above for all pairs. Sum, subtract
$\lambda\|w\|^2$ and divide by $\|s\|^4$ to obtain $f(s/\|s\|)$.
The axial value is
\[
 \mu=-\frac{2512509782986241205542541115149659}{6595475686455118357338712740624}.
\]
\begin{proof}[Proof of the upper bounds in \eqref{eq:windows}]
Use the corrected axial path $Y+t s+t^2 w$ for the first input
above. The parameters for the two allowances are
\[
 \begin{array}{c@{\qquad}c}
 e&t\\ \hline
 0.02&0.02356\\
 0.001&0.00526
 \end{array}
\]
Direct evaluation of all pair energies gives
$0<q=t^2\|s\|^2+t^4\|w\|^2<1/5$, $0<\Delta\le e$ and
$\Delta<m_+q$. \Cref{normalradius} gives $\delta^2=q$.
These are feasible upper witnesses regardless of how far the
small-excess minimizing branch continues.
\end{proof}

\section{Consequences and open questions}\label{sec:questions}
\textbf{A scale-free consequence.}
For a thirteen-atom shape $X$ in arbitrary length units set $\sigma=(S_{12}/S_6)^{1/6}$.
Equation~\eqref{eq:scale} gives $\E(\sigma X)=-S_6^2/S_{12}$ in
pair-minimum units. Thus
\[
 \frac{287282}{6481}-\frac{S_6^2}{S_{12}}
 \ \ge\ \min\{1/50,23.5\delta(\sigma X)^2\}.
\]
In particular a near-extremal inverse-power ratio controls the
geometry after a single common rescaling.

\textbf{Beyond the certified sublevel.}
\Cref{th:stability} excludes every other stationary orbit
through excess $0.02$. For scale, the second-lowest minimum in
the numerical survey of Nos~\cite[Table~4.1, p.~65]{nos} has energy
about $-41.47$, roughly $2.86$ above the optimum.
Certification of individual stationary points~\cite{alpha}
leaves open the possibility of missed minima or intervening saddles. How much
farther does the rigorous exclusion extend?
The distance to the next stationary energy and the range of
optimality of the axial twist are separate questions. Even at
$e=0.001$ the two bounds in \eqref{eq:windows} leave open whether the extremizer
lies on the analytic branch. Following that branch would still
require a comparison with competing directions.

\textbf{Other cluster sizes.}
For $n\ge2$ the centroid identity holds with $1/(n-1)$ in place
of $1/12$, and the
insertion argument only uses separation and a binding threshold.
The sharp shell inequality uses all three inner products of the
icosahedron. For which other clusters can a centroid comparison
identify an atom with a sufficiently restricted set of neighbours
to make a sharp angular comparison possible?

\subsection{Checking the computations}\label{sec:checks}
Run \texttt{make} in the verification directory to check the hashes
and replay all five stages. For one stage use its name from
\Cref{tab:replay}, for example \texttt{make STAGE=leaves}. Both sign checks use the same rational witnesses
and rely on SymPy for exact polynomial and matrix arithmetic.
The checks use Python integers and \texttt{Fraction}, represent
$\mathbb Q(\sqrt5)$ by pairs of rationals and use NumPy object arrays.
For Bernstein subdivision, the verifier bounds the scaled coefficients
before switching to signed 64-bit NumPy arithmetic.
The window calculation checks the fourth block of \Cref{app:data}
and \Cref{wide}. The files \texttt{exact/window.json}
and \texttt{exact/modulus.json} link the local checks to \Cref{th:global}.

The matrices are constructed from the trial coordinates and pair
formulas. \Cref{app:local} uses \texttt{local/basin.py}.
For \eqref{eq:pairs}, \texttt{exact/bond\_bounds.py} constructs the seven forms
per window. For \eqref{eq:parity}, \texttt{exact/parity.py} checks the Schur
complement. The two quartic evaluations and upper witnesses use
\texttt{exact/twist.py}. The \texttt{leaves} stage
checks the saved covers of \Crefrange{sec:sharp}{window}.

\begin{table}[htbp]
\centering\small
\caption{Counts for the verification stages. The first three stages
count all visited boxes, including roots. Each centroid list follows
the order in \Cref{sec:return}.}
\label{tab:replay}
\begin{tabular}{@{}lll@{}}
\toprule
Stage & Test & Count\\\midrule
\texttt{global} & Projection & $85\,777$\\
 & Centroid & $2876,1862,476,120$\\
 & Sharp shell & $640$\\
\addlinespace
\texttt{signs} & Sharp shell & $641$\\
 & Centroid & $1499,1863,477,121$\\
\addlinespace
\texttt{window} & Projection & $88\,379$\\
 & Centroid & $2892,1908,490,122$\\
 & Outer radii & $28,382$\\
 & Angular intervals & $297,451,557$\\
\midrule
\texttt{modulus} & \multicolumn{2}{l}{Finite bounds, limiting coefficient and slope}\\
\texttt{leaves} & Bernstein roots & $29$\\
 & Terminal boxes & $6565$\\
\bottomrule
\end{tabular}
\end{table}

\clearpage
\appendix
\section{Rational witnesses for the shell and centroid comparisons}\label{app:data}
Each row $\mathsf M_k$ lists the upper triangle of a symmetric matrix,
in row order, including its diagonal. Indented lines continue the
same row. The vectors follow the matrices. The Fourier rows appear
in \Cref{lem:floor}. These are the only polynomial witness
data needed for the global comparison. The Legendre convention throughout
is $P_0=1$, $P_1=t$ and
$(k+1)P_{k+1}=(2k+1)tP_k-kP_{k-1}$.

\subsection*{Sharp shell}
Use the following rationals without rescaling, with matrices of
order three, in \Cref{sec:sharp}.
\begingroup\footnotesize
\begin{verbatim}
M0  0 0 0 0 0 0
M1  2130843242061541/472537811250000000 -19678379710510621/1417613433750000000
    30413/10000000 300041/5000000 -177593/10000000 7681/1250000
M2  6903702176291603/11025882262500000 73646775993431809/283522686750000000
    -109257/625000 1377669/10000000 -744749/10000000 489429/10000000
M3  114654706444428133/118134452812500000 794929/2500000 -1306373/10000000 23969/156250
    -637819/10000000 16587/625000
M4  147954866719928867/220517645250000000 795613/2500000 -1222883/10000000
    2714923/10000000 -134817/1250000 214577/5000000
M5  999723/5000000 1475269/10000000 -33407/2000000 508659/2500000 -117503/2500000
    70581/5000000
M6  0 0 0 55599/5000000 -32591/10000000 9661/10000000
M7  0 0 0 0 0 0
M8  198053/5000000 8669/156250 -84757/2000000 388609/5000000 -118717/2000000
    226749/5000000
M9  263627/10000000 100381/2500000 -29879/1250000 611653/10000000 -11377/312500
    216831/10000000
u   0 123813/2000000 -287757/10000000
f   428653/2500000 35213/2500000 233/200000
\end{verbatim}
\endgroup

\clearpage
The following two records use matrices of order six. Divide every
entry, including vector entries, by $10^9$.
The unmarked record applies to $[0.2,2.2]$. In the marked record
the central interval is $[0,0.2]$ and the ordinary interval is
$[0.6152,2.2]$. The same marked record is used for all three
inequalities in \Cref{sec:return}.

\subsection*{Centroid without a marked atom}
\begingroup\footnotesize
\begin{verbatim}
M0  152388010 85187220 -830647670 420145950 251025540 -43411020 297173100 -1082110680
    -594293130 1197973080 105897820 6057271490 -237679800 -3986586660 -85585890
    3913679210 -2822208550 -552220210 4896196790 480180410 80278780
M1  440173380 -681731890 1235190080 505681170 -830031970 17355460 1118743070 -2492982600
    -571363320 1686534790 -242650730 14977695700 -6060229570 -10423865350 6863125700
    6260630700 4339575970 -5042653960 7258593370 -4850728880 4526466570
M2  62169430 -626039780 428519230 805996390 -413232070 -289672350 6340753110 -4713399430
    -7888803440 4591395440 2678525580 7397374630 2999278010 -7649180230 673195580
    11922746380 -2595477240 -5292803400 7933482560 -959098330 2954573610
M3  463764830 -982025360 -567369880 1229248420 323844440 -190809010 5405228900 463602880
    -8893620170 299798760 3407858100 857842300 -108277400 -614854650 -432976630
    15157039810 -1005789690 -6187485360 518219570 756917990 2791575220
M4  583572480 -509287370 -1705658200 563551530 1115014850 -71779390 444477620 1488565490
    -491827860 -973098930 62645690 4985374420 -1647170020 -3259010840 209797800 544254260
    1076780840 -69330520 2130478210 -137146640 8850040
M5  314948640 259049430 -910108090 -576405910 542602780 266866560 238637090 -601440360
    -375726200 309306790 110168490 3477682800 2232456470 -2357170250 -1401017950
    1433957970 -1520735670 -909588200 1669560050 1046151140 694164570
M6  45554130 219708990 42744800 -306385190 -95524970 73465170 1059906560 206207300
    -1478029330 -460823740 354401360 40139720 -287548710 -89666430 68941540 2061137410
    642612990 -494224050 200382260 -154076140 118525510
M7  455790 10559180 1440260 -25471890 -543720 16152190 259249720 78409380 -551621410
    -60602050 318101000 219546030 168590510 -233274410 -260653160 1748361490 -239239820
    -1288168290 250116080 317357300 1040695940
M8  3741240 14553140 -38759850 -68809570 40476400 59009490 56813680 -151202200 -268931430
    157159660 229918870 402661370 715131220 -420023370 -612837920 1276339220 -736866280
    -1085000350 451559250 644340990 934673440
M9  52380 -219270 -1798090 -2351510 1822770 2678360 1145210 9305520 12167180 -9433340
    -13859170 76309720 99778100 -77347520 -113648900 130505460 -101147520 -148632160
    78421650 115210740 169302700
u   1766800 12846010 11278900 -70092680 6264300 55447270
f   -338744730 602179490 -1182591090 -72556750 663562880 -151576460
\end{verbatim}
\endgroup

\clearpage
\subsection*{Centroid with a marked atom}
\begingroup\footnotesize
\begin{verbatim}
M0  36077202 -11838469 -111338285 32061999 -1657904 14054467 3905720 36638289 -10550718
    182856 -4624937 344585274 -99227076 1719542 -43496478 28584380 -495202 12525656
    13246099 -217064 5500719
M1  45933895 -93521592 16291194 113944173 -2447936 29449934 294419155 -354089908
    -185115355 -258085877 -204119405 1049850448 -129887477 857898252 476551165 316031613
    -147062709 -2064953 706646223 381665466 227125557
M2  4492448 64880637 -57982027 -17200033 -5295800 -10592356 1667938390 -1001520799
    -819365197 -175865688 -170491990 786155835 349484862 90591953 140839647 512432835
    97968603 54086109 19772260 14852205 25445312
M3  283809151 -277554979 -108007784 118191518 -8225837 5105151 1731409352 -316205660
    -960694517 -48008591 -29333360 163000791 199202327 19326604 5089995 538426653
    29021201 16215809 2400605 786520 507715
M4  392120264 -408444288 -365343326 151493324 -322518 5131881 425469040 380562306
    -157804357 335932 -5345648 340413624 -141151783 300502 -4781561 58540390 -124583
    1982710 10321 -4259 77228
M5  378201938 49242444 -443129459 -145966514 303920 1995131 6424310 -57696506 -19008385
    39731 259927 519227620 171028607 -356033 -2337643 56350110 -117467 -770197 10309 1575
    20596
M6  196402352 329546728 -192552446 -276788421 -15914364 9306037 552990047 -323103329
    -464451513 -26704328 15615546 188797690 271376618 15603198 -9124077 390105925
    22429130 -13115587 1299658 -754144 451035
M7  65039191 184535832 -3320757 -83992406 -2674729 -2823245 525838706 -16089257
    -247524150 -6448052 -8697658 20710532 32550195 -3381135 2257115 147397361 -1387508
    6555045 722798 -245949 350094
M8  24458050 63246262 30618826 11830781 1174695 -2612581 261221988 76745167 -72197084
    -1921771 -7808769 38420449 17414229 1596486 -3245505 114023860 5793798 -158153 318642
    -72194 300546
M9  8748121 16305774 9730278 6295307 -1146138 551337 34217427 10985389 -2427625 -2582152
    866678 24452417 33904468 -435002 921565 57701533 837018 1005239 212402 -53334 51804
u   -11341952 -1126023 16430707 -20990579 140876 -19360964
f   -166959554 149131814 -104745534 -34237029 -115461887 -27997984
h   61663705 -58749688 -96401842 145784387
p   655152438 133
\end{verbatim}
\endgroup
\clearpage
\subsection*{Shell kernel for \texorpdfstring{\Cref{wide}}{the stability estimate}}
The convention is the same as for the sharp shell kernel.
Here the two radii belong to $[0.91,1.09]$. Use these entries
without rescaling.
\begingroup\footnotesize
\begin{verbatim}
M0  0 0 0 0 0 0
M1  1181858590523/118134452812500000 -107100205877207/1417613433750000000 449/5000000
    291/500000 -679/1000000 8159/10000000
M2  1627664786123797/3445588207031250 51166322501803657/70880671687500000 -398139/500000
    11031007/10000000 -1216801/1000000 13422429/10000000
M3  96427653638939491/118134452812500000 1731603/2500000 -6094537/10000000
    5698189/5000000 -12770123/10000000 7506297/5000000
M4  119992254992267111/220517645250000000 5068611/10000000 -4310407/10000000
    7652903/10000000 -3911633/5000000 1672337/2000000
M5  1313041/10000000 958161/5000000 -573157/5000000 699221/2500000 -52281/312500
    500429/5000000
M6  0 0 0 1/100000 0 101/10000000
M7  0 0 0 0 0 0
M8  57933/2000000 201631/5000000 -137703/1250000 140377/2500000 -383411/2500000
    4189679/10000000
M9  248399/10000000 358473/10000000 -209211/10000000 517427/10000000 -301921/10000000
    44077/2500000
u   0 1090659/10000000 -2028353/10000000
f   3665231/10000000 104529/1000000 -1807193/10000000
\end{verbatim}
\endgroup

\section{Local quadratic estimates in shell units}\label{app:local}
\begingroup\small
Let $X$ denote the trial in units of $\rr$. As in \Cref{sec:sharp},
$V(q)=y^2 q^{-6}-2yq^{-3}$, $y=\rr^{-6}$.
For each column $(\rho,m)$ in \Cref{window} and for $(0.12,4)$ we prove
\[
 \E(X+u)-\E(X)\ge m\|u\|^2 \qquad (\|u\|\le\rho)
\]
on the linear slice
$\sum_i u_i=0,\ \sum_i X_i\times u_i=0$.
These equations hold for every optimally aligned displacement by
differentiating with respect to translations and rotations. They also
hold along the segment from the trial to that displacement.

\textbf{A lower bound for one pair.}
For one pair put $d=X_i-X_j$, $w=u_i-u_j$, $p=|d|^2$,
$\ell=2d\cdot w$, $v=|w|^2\le2\rho^2$ and $t=\ell+v$.
Define the continuous divided difference
\[
 c(t)=\frac{V(p+t)-V(p)-V'(p)t}{t^2},\qquad c_0=c(0)=V''(p)/2.
\]
We construct $B<c_0$ with $Bc_0>0$ such that
\[
 c(t)t^2\ge B\ell^2-\frac{Bc_0}{c_0-B}v^2. \tag{B.1}\label{eq:minorant}
\]
Whenever $c(t)\ge c_0$, completion of the square gives \eqref{eq:minorant} directly.
Let $a_0\le\sqrt p\le b_0$ be rational enclosures, $h_\rho=1.41422\rho$,
$q_-=(a_0-h_\rho)^2$, $q_+=(b_0+h_\rho)^2$. The verifier checks $a_0>h_\rho$.

\textbf{Short pairs.} For $4p^3<5y$ and $x=(p+t)/p$,
\[
 \frac{p^8 c(t)}{y^2}=
 \sum_{i=1}^6(7-i)x^{-i}
 -\frac{2p^3}{y}\sum_{i=1}^3(4-i)x^{-i}.
\]
Thus $x c(t)$ decreases because the coefficients for $i\ge2$ are
positive. Set $B=c(q_+-p)(1+\sqrt{q_+}/b_0)^2/4$, checked to satisfy
$0<B<c_0$. This also proves positivity of $c$ over the whole interval.

For $t\le0$ we have $c(t)\ge c_0$. If $t\ge0$ and $\ell\ge0$,
Cauchy gives $\ell\le2p(\sqrt{x}-1)$, hence
\[
 c(t)t^2\ge c(t)(1+\sqrt x)^2\ell^2/4\ge B\ell^2.
\]
The coefficient decreases as the product of $xc(t)$ and
$(1+1/\sqrt x)^2/4$. For $t\ge0$ and $\ell<0$, $\ell^2\le v^2$
and $Bc_0/(c_0-B)>B$.

\textbf{Long pairs.} For $5q_-^3>14y$, $V'''(q)=24yq^{-9}(5q^3-14y)>0$
on the interval. The integral formula
$c(t)=\int_0^1(1-s)V''(p+st)\,ds$ gives monotonic increase.
Use $B=c(q_--p)<c_0<0$. When $t\ge0$ use completion of the square.
When $t\le0$ we have $\ell\le t\le0$, so $c(t)t^2\ge B\ell^2$.
The four trial pair types satisfy one of these two tests. Thus, putting
$A=V'(p)-2\rho^2 Bc_0/(c_0-B)$, the bound for a single pair is
\[
 V(p+t)-V(p)-V'(p)\ell\ge Av+B\ell^2 .
\]
Indeed $v^2\le2\rho^2 v$. The letters $A,B$ here are coefficients
for this pair and radius only.

\textbf{Matrix certificate.}
Stationarity of the trial cancels the sum of the linear terms.
It remains to verify on the slice that
\[
 \sum_{i<j}(Av+B\ell^2)\ge m\|u\|^2 .
\]
The verifier \texttt{local/basin.py} places the two poles on the third
axis and the two pentagons at heights $\pm1/\sqrt5$ with radius
$2/\sqrt5$ and opposite horizontal directions. The first upper
vertex has azimuth zero. The metric in the basis
$(e_1,\sin(2\pi/5)e_2,e_3)$ is diagonal with entries
$1,1-\cos^2(2\pi/5),1$. Since $\cos(2\pi/5)=(\sqrt5-1)/4$,
the coordinates, metric and pair coefficients lie in $\mathbb Q(\sqrt5)$.
For $a_0,b_0$ use lower and upper bounds on $\sqrt p$ by integer
square roots at scale $10^{10}$, verified by squaring.

Subtract $m$ times the metric from the matrix of the sum and add
ten times the squared coordinate norms of the two slice equations.
Computing the cross products on coordinate triples preserves their
summed vanishing under an invertible change of basis. Enclose each
entry of the resulting $39$ by $39$ matrix within $10^{-5}$ of a
rational rounding. Subtract $39\cdot10^{-5}$ from each rounded
diagonal to dominate the error by row sums. Exact elimination with
positive pivots proves positivity for all eight matrices. The verifier
also checks the trial energy and the vanishing gradient exactly.
\endgroup
\section*{Declarations}
\subsection*{Use of artificial intelligence}
The author used OpenAI Codex Astra to assist with exploration,
manuscript revision and verification code.
The author reviewed and edited the resulting material and takes
responsibility for the content of this article.

\subsection*{Competing interests}
The author declares no conflict of interest.

\subsection*{Data and code availability}
The \href{https://doi.org/10.5281/zenodo.25820152}{Zenodo record
\texttt{10.5281/zenodo.25820152}} includes the verification code,
rational witnesses and certified covers. Run \texttt{make} with
uv and Python 3.14 in the extracted verification directory or in
\texttt{anc/} of the arXiv source. The SHA-256 digest of the
manifest \texttt{SHA256SUMS} is
\begin{center}\small
\texttt{7999b8f2b76791de28bdffa834da416adf50cca936e4df5c4f1ba23b36717f37}
\end{center}

\end{document}